\documentclass[11pt,a4paper]{article}

\usepackage[margin=23mm,top=22mm,bottom=23mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype}
\usepackage{graphicx,booktabs,tikz,enumitem,caption,needspace}
\usetikzlibrary{shapes.geometric}
\usepackage[scaled=.93]{helvet}
\usepackage{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\definecolor{ocean}{HTML}{40536C}
\definecolor{rulegray}{HTML}{8C8C8C}
\hypersetup{pdftitle={Bounds on the exponent of exact planar k-means},pdfauthor={Rishikesh Gajjala},pdfsubject={Exact algorithms and conditional lower bounds for planar k-means},pdfkeywords={Euclidean k-means, exact algorithms, planar separators, lower bounds},colorlinks=true,urlcolor=ocean,citecolor=ocean,linkcolor=ocean,bookmarksnumbered=true}
\setlist{itemsep=2pt,parsep=1pt,topsep=5pt,leftmargin=2em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{claim}[theorem]{Claim}
\crefname{claim}{Claim}{Claims}
\Crefname{claim}{Claim}{Claims}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Rbbb}{\mathbb{R}}
\newcommand{\Zbbb}{\mathbb{Z}}

\newcommand{\Qbbb}{\mathbb{Q}}
\newcommand{\Fcal}{\mathcal{F}}
\newcommand{\opt}{\mathsf{opt}}
\newcommand{\restatetheorem}[2]{\par\medskip\noindent
  \textbf{Theorem~\ref{#1} (restated).}\enspace\textit{#2}\par\smallskip}
\newcommand{\proofref}[1]{\par\smallskip\noindent\emph{Proof of \cref{#1}.}\enspace}

\newcommand{\energy}{\mathsf{en}}
\newcommand{\Wbbb}{\mathbb{W}}
\newcommand{\Xbbb}{\mathbb{X}}
\newcommand{\pen}{\mathsf{pen}}
\definecolor{gmSetColor}{HTML}{F49432}
\definecolor{gmCurve}{HTML}{BD2D28}
\tikzset{
 gm/.style={line cap=round,line join=round,baseline=(current bounding box.center),
            every node/.style={gmLabel}},
 gmLabel/.style={font=\footnotesize,text=black},
 gmPanel/.style={font=\small,text=black},
 gmV/.style={circle,inner sep=0pt,minimum size=3.4pt,fill=black},
 gmE/.style={draw=black,line width=.5pt},
 gmSetV/.style={gmV,draw=black,line width=.4pt,fill=gmSetColor},
 gmHl/.style={draw=gmCurve,line width=1.3pt},
 gmShade/.style={gmE,fill=gmSetColor,fill opacity=.19},
 pwpole/.style={circle,inner sep=0pt,minimum size=5pt,draw=black,
                line width=.9pt,fill=white},
 kmTerminal/.style={pwpole,minimum size=14pt,inner sep=1pt},
 kmNumber/.style={fill=white,inner sep=1.2pt},
 kmWhite/.style={pwpole,minimum size=4.2pt,line width=.65pt},
 kmBlack/.style={gmV,minimum size=4.8pt},
 kmGuide/.style={draw=rulegray,line width=.5pt}
}
\title{Bounds on the exponent of exact planar \(k\)-means}
\author{Rishikesh Gajjala}
\date{}
\makeatletter
\renewcommand{\maketitle}{%
  \begin{center}
  {\LARGE\bfseries \@title\par}
  \vspace{9pt}
  {\large \@author\par}
  \vspace{2pt}
  {\normalsize Pramaana Labs\par}
  \end{center}}
\makeatother
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\begin{document}
\maketitle
\begin{abstract}
We give a deterministic \(n^{O(k^{28/29})}\)-time algorithm for exact continuous \(k\)-means on \(n\) rational points in the plane. Under sparse Almost ETH, no deterministic algorithm decides the problem in \(n^{O(k^\alpha)}\) time for fixed \(0\le\alpha<\alpha_*\approx0.69499958\), including \(\alpha=1/2\), even on distinct integer points. Both bounds allow a polynomial factor in the input bit length. We also prove unconditional \(\mathsf{W}[1]\)-hardness parameterized by \(k\).
\end{abstract}

\section{Introduction}\label{sec:intro}

In continuous planar \(k\)-means, we choose at most \(k\) centers anywhere in the plane to minimize the sum of the squared distances from the input points to their nearest centers. Bai, Fomin and Xu~\cite[Section~6]{BFX} left open whether the problem admits an exact algorithm with running time \(n^{O(\sqrt{k})}\). We give a conditional negative answer for deterministic algorithms in the bit model. Our algorithm reduces the exponent of \(n\) from \(O(k/(\log k)^{2/3})\) to \(O(k^{28/29})\).

\paragraph{Why the centers matter.}
If we must choose the centers from a list of \(m\) candidates, Cohen-Addad, de Mesmay, Rotenberg and Roytman~\cite[Theorem~7.1 and the paragraph following it]{Cohen} give an algorithm running in \(n\,m^{O(\sqrt{k})}\) time. Their method, following Marx and Pilipczuk~\cite{MP}, guesses a short separator in the Voronoi diagram of an optimum. Knowing the centers on this separator allows the two sides to be solved separately.

For continuous centers, let \(P=(x_i)_{i=1}^n\) be a sequence of points in \(\Rbbb^2\). For a positive integer \(k\) write
\begin{equation}\label{eq:opt}
 \opt_k(P)=\min_{\mu_1,\ldots,\mu_k\in\Rbbb^2}\sum_{i=1}^n\min_{1\le j\le k}\|x_i-\mu_j\|^2 .
\end{equation}
The decision problem asks whether \(\opt_k(P)\) is at most a given threshold. We allow repeated points unless specified otherwise. The empty input has cost zero. For any nonempty set \(C\) of indices the best center is the mean \(\bar x_C\), by the identity
\begin{equation}\label{eq:variance}
 \sum_{i\in C}\|x_i-y\|^2=\sum_{i\in C}\|x_i-\bar x_C\|^2+|C|\|y-\bar x_C\|^2 .
\end{equation}
Thus \eqref{eq:opt} is the minimum sum of cluster costs over partitions into at most \(k\) nonempty clusters. The mean of a cluster meeting a separator may depend on points on both sides. Even on a line, the means of subsets of a fixed size can all be distinct, as happens for the numbers \(1,2,4,\ldots,2^{n-1}\).

There is an important exception. On the integer grid \([-U,U]^2\), every mean is an integer vector in \([-nU,nU]^2\) divided by an integer between one and \(n\). This gives at most \(n(2nU+1)^2\) candidates~\cite[Section~1.2]{BFX}. The finite-candidate algorithm therefore gives \(n^{O(\sqrt{k})}\) time when \(U\) is polynomial in \(n\). The hard instances in this paper allow much larger coordinates.

\subsection{Results}\label{sec:results}

For real inputs we count arithmetic operations and comparisons on a real RAM. For rational inputs we count bit operations and write \(\ell\) for the total bit length, including the threshold in the decision problem. All logarithms have base two unless indicated otherwise. To compare upper and lower bounds we use the exponent
\[
 \xi=\inf\left\{\alpha\ge0:
     \begin{array}{l}
     \text{a deterministic algorithm decides the problem on rational inputs}\\
     \text{in } n^{O(k^\alpha)}\ell^{O(1)}\text{ bit operations}
     \end{array}\right\}.
\]

\paragraph{Upper bound.}
Inaba, Katoh and Imai~\cite{IKI} gave an exact \(O(n^{kd+1})\)-time algorithm in fixed dimension \(d\). In the plane, Bai, Fomin and Xu~\cite[Theorem~1]{BFX} obtained \(n^{O(k/(\log k)^{2/3})}\) time. Our algorithm replaces the logarithmic saving in the exponent by a polynomial saving.

\newcommand{\upperstatement}{There is a deterministic algorithm that, given \(n\) points in the plane and a positive integer \(k\), outputs an optimal partition for continuous \(k\)-means and its means using \(n^{O(k^{28/29})}\) arithmetic operations and comparisons. On rational inputs of total bit length \(\ell\) it uses \(n^{O(k^{28/29})}\ell^{O(1)}\) bit operations.}
\begin{theorem}\label{thm:upper}\upperstatement\end{theorem}

The improvement is asymptotic. The degree thresholds in our algorithm have large absolute constants. For bounds in terms of \(n\) alone, Tan~\cite{Tan} gives a \(2^{o(n)}\)-time algorithm up to polynomial factors when \(d=(\log n)^{o(1)}\). Bai, Bjerde, Fomin, More and Xu~\cite[Theorem~1.1]{BBFMX} give a deterministic \(2^{O(\sqrt n(\log n)^3)}\)-time algorithm in the plane. The mean provides the one-center oracle in their theorem.

\paragraph{The hypothesis.}
We use the deterministic sparse form of Almost ETH~\cite[Hypothesis~3 and Lemma~4]{Manurangsi}, as in Karthik C. S. and Minzer~\cite[footnote~1]{KM}.
\begin{quote}\itshape
For every constant \(\gamma\in(0,1)\), no deterministic algorithm decides satisfiability of 3-CNF formulas on \(s\) variables with \(O(s)\) clauses in time \(2^{O(s^{1-\gamma})}\).
\end{quote}
We use this sparse formulation throughout. It is equivalent to the version with input parameter \(s+m\) for \(m\) clauses. On sparse formulas \(s+m=O(s)\), and an arbitrary formula can be padded with unused variables up to \(\max(s,m)\) to make it sparse. Quantitative sparsification~\cite{IPZ,CIP} gives equivalence to Weak ETH~\cite[Corollary~2.3]{MITSH} and hence to the Satisfiability Hypothesis of Stearns and Hunt~\cite{SH,MITSH}.

The distinction from the Exponential Time Hypothesis (ETH) matters here. In October 2026, OpenAI~\cite{Ope} and Anthropic~\cite{Ant} announced subexponential algorithms for bounded-width satisfiability. The reported bounds have the form \(2^{s^{1-o(1)}}\) with an exponent \(o(s)\)~\cite{MITSH}. Such a bound would refute ETH but is consistent with Almost ETH, which excludes a fixed power saving in the exponent.

\paragraph{Lower bound.}
A recursive construction in \cref{sec:wire} transmits a word of length \(t\) using \(O(t^{p_*})\) vertices and edges. The size recurrence gives \(p_*\) as the unique solution in \((1,3/2)\) of
\begin{equation}\label{eq:wire14}
 2(2/3)^{1/(p_*-1)}+2^{-1/(p_*-1)}=1 .
\end{equation}
Set \(\alpha_*=1/p_*\approx0.6949995837\). We derive \eqref{eq:wire14} and certify the numerical value in \cref{sec:wire-size}.

\newcommand{\lowerstatement}{Assume Almost ETH. For every fixed \(0\le\alpha<\alpha_*\), no deterministic algorithm decides continuous planar \(k\)-means in \(n^{O(k^\alpha)}\ell^{O(1)}\) bit operations, even for \(n\) distinct integer points and an integer threshold. For every fixed \(\rho>0\) the exclusion still holds when each coordinate and the threshold use \(O((\log n)^{1+\rho})\) bits.}
\begin{theorem}\label{thm:lower}\lowerstatement\end{theorem}

Under Almost ETH, \cref{thm:upper,thm:lower} give
\begin{equation}\label{eq:interval}
             \alpha_* \le \xi \le 28/29 .
\end{equation}
In particular, the conditional lower bound excludes \(n^{O(\sqrt{k})}\ell^{O(1)}\) bit time. The argument concerns bit complexity. It leaves open the corresponding question for algorithms with unrestricted real arithmetic. The restriction \(\rho>0\) is essential for this conclusion about coordinate size. At \(\rho=0\) the coordinates have polynomial magnitude and the list of candidate means above gives a square-root algorithm.

\paragraph{Comparison with earlier lower bounds.}
Mahajan, Nimbhorkar and Varadarajan~\cite{MNV} proved NP-hardness in the plane. Under Almost ETH, the reduction of Bai, Bjerde, Fomin, More and Xu~\cite[Theorem~A.1]{BBFMX} excludes \(2^{O(n^{1/2-\varepsilon})}\ell^{O(1)}\) bit time for every fixed \(0<\varepsilon<1/2\), even for distinct integer points of polynomial magnitude. This already gives \(\xi\ge1/2\). Indeed, we may assume \(k\le n\), so
\[
      n^{O(k^{1/2-\varepsilon})}
          \le 2^{O(n^{1/2-\varepsilon}\log n)}
          \le 2^{O(n^{1/2-\varepsilon/2})}.
\]
\Cref{thm:lower} extends the exclusion to \(1/2\le\alpha<\alpha_*\). The ETH-based result of Cohen-Addad, de Mesmay, Rotenberg and Roytman~\cite[Theorem~6.2]{Cohen} concerns planar \(k\)-median with penalties, a different objective.

Bai, Fomin and Xu~\cite[Theorem~2]{BFX} established \(\mathsf W[1]\)-hardness parameterized by \(k\) in every fixed dimension \(d\ge3\). The planar case was also raised by Bentert, Fomin, Golovach, Saha, Seetharaman, Simonov and Upasana~\cite{BFG}. Our reduction gives this hardness in the plane independently of Almost ETH (\cref{cor:parameter}).

\subsection{Two ideas behind the bounds}

\paragraph{The algorithm.}
Triangulate the Voronoi cells of an optimum. Opposite sides carry vectors of crossing counts that cancel in pairs (\cref{sec:witness}). This certifies that every input point is used exactly once, even if a candidate solution has no planar drawing. An optimum has a planar certificate with \(O(k)\) local choices, called labels.

We repeatedly replace blocks of labels by single labels. The hard part is accounting for centers used by several blocks. We leave the coordinates of high-degree centers as variables and group the pieces so that each block touches at most two such centers. Fixing the point counts leaves affine comparisons in at most four parameters. By \cref{lem:joint}, a tuple of simultaneous strict minima can be identified by recording at most four lists and their winners. Applying this at every depth of a separator recursion controls the growth of the new lists. A sum over the scales in \eqref{eq:scales} balances their size against the number of labels needed for an optimum.

\paragraph{The reduction.}
Group a sparse formula on \(s\) variables into a binary constraint problem on \(q=O(r\log r)\) variables of degree at most three, with domains of size \(2^{O(s/r)}\). Here \(r\) grows as a sufficiently small power of \(s\). We realize this problem with \(k=O(q^{p_*})\) centers in time \(2^{O(s/r)}\). For \(p_*\alpha<1\), an algorithm with exponent \(k^\alpha\) would save a fixed power in the exponent for satisfiability (\cref{sec:consequence}).

After minimizing a quadratic term at a center, its cost contains the negative square of a vector sum. The two coordinates can thus check two independent equalities at a crossing. We use one crossing for entire words of digits. The main cost is transmitting a word to several destinations while controlling the products between digits in its square. A recursive split into two low blocks and a high block gives \eqref{eq:wire14}. Sections~\ref{sec:wire} and~\ref{sec:routing} give these constructions in a graph model. Sections~\ref{sec:selectors} and~\ref{sec:layout} realize the graph by distinct planar integer points.
\section{Local descriptions of clusterings}\label{sec:witness}

We begin by certifying that the clusters partition the input indices. The certificate can be checked one pair of local choices at a time. We will use a geometric drawing to obtain a small planar description of one optimum. The checks themselves use only sums of vectors, so they certify a partition even for choices that have no common drawing. This distinction lets us search for parts of an optimum independently in \cref{sec:solver}.

For the empty input return the empty partition. If \(k=1\), use the mean by \eqref{eq:variance}. If there are at most \(k\) distinct points, use each as a center. For the rest of the algorithm assume \(1<k<n\) and more than \(k\) distinct points.

\subsection{Diagrams}\label{sec:diagrams}

A local choice will initially describe a triangle in the drawing. It must specify how the triangle meets its neighbors and how much it costs to assign its points to a center whose position is still unknown. We can express the second piece of information with three coefficients. A quadratic term in a variable \(z\in\Rbbb^2\) has the form
\begin{equation}\label{eq:quadratic}
      a\|z\|^2-2b\cdot z+c,\qquad a\in\Zbbb_{\ge0},\quad a=0\implies b=0 .
\end{equation}
For a set of input indices, \(a\) is its cardinality, \(b\) the sum of its points and \(c\) the sum of their squared norms. Adding terms combines these data without knowing the center. The minimum of a sum with total coefficients \(a,b,c\) is \(c-\|b\|^2/a\) at \(b/a\) if \(a>0\), and \(c\) otherwise.

\begin{definition}\label[definition]{def:diagram}
A \emph{catalogue} is a finite list of labels. Each label has a nonnegative constant cost, two nonnegative integer counts, called the source count and the center count, and two lists of entries.
\begin{enumerate}
\item A \emph{matching entry} is a symbol with a prescribed opposite. Taking the opposite is an involution.
\item A \emph{center entry} specifies one quadratic term.
\end{enumerate}
A \emph{diagram} over the catalogue consists of a finite multiset of occurrences of labels, called \emph{ordinary vertices}, and a set of continuous vertices, called \emph{centers}. The matching entries are paired, each with its opposite, giving edges between their ordinary vertices. A pair at the same vertex is allowed. Each center entry is assigned to one center, giving an edge to that center. Each center has one variable \(z\in\Rbbb^2\).

The cost is the sum of the label costs and the minima, at each center separately, of the sum of its terms. A diagram may also use a separate list of \emph{closed choices}, each with a constant cost and the two counts, but no entries. A closed choice may be used repeatedly. A diagram is \emph{feasible} if the sum of the source counts is one and the sum of the center counts plus the number of explicit centers is at most \(k\). Both sums include the closed choices.
\end{definition}

The source count will ensure that the entire input is covered once. The center count records centers already minimized inside a label. Initially all centers are explicit. A closed choice records a part whose cost and counts are known and that has no remaining contacts with the rest of the diagram. The initial list of closed choices is empty. We can omit empty centers and any closed choice with both counts zero, since costs are nonnegative.

\subsection{Drawing the diagram of an optimum}\label{sec:fan}

We first construct the vertices and edges of a diagram as in \cref{def:diagram}. Later we choose the entries so that adjacent vertices match. To ensure every input point lies in exactly one triangle, we first exclude ties between optimal centers.

An optimum uses \(k\) distinct nonempty centers, because an unused center could be placed at a point of positive cost. Each center is the mean of its assigned points. Each point has a unique nearest center. If a point tied with another center, moving it there at fixed centers would preserve the cost. Its old cluster cannot be a singleton, since a singleton has cost zero and the centers are distinct. The mean of the receiving cluster then changes, strictly decreasing the cost on reoptimization.

Clip the Voronoi diagram to an axis-parallel rectangle containing all points and centers strictly inside. Each cell is a convex polygon of positive area. To count sides, suppress redundant degree-two vertices other than the four rectangle corners. All remaining non-corner vertices have degree at least three, and Euler's formula bounds the number of sides by \(O(k)\) even at multiple ties. Triangulate every cell by a fan from a generic interior point of the cell. It can be chosen off the finitely many lines joining a polygon vertex to an input point, so that no input point lies on any triangle edge. The fan apex is an auxiliary location, independent of the actual center.

Place an ordinary vertex at the barycenter of each triangle and draw the center of each cell at its fan apex. Join each barycenter to its apex and to the midpoints of the three sides. The four segments have disjoint interiors, and the segments meeting at a shared midpoint join the two adjacent barycenters. This gives a planar drawing. The sides on the rectangle have no second triangle, so we add one ordinary dummy vertex per boundary segment, connected to the incident triangle. Join the dummies by a path in counterclockwise boundary order starting at the lower left. These connections can be drawn just outside the rectangle. The ordinary subgraph is connected and has maximum degree at most three. The entire graph has \(O(k)\) vertices and edges. \Cref{fig:diagram} shows the construction for two cells.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=.98cm,y=.98cm]
\path[gmShade] (0,0) rectangle (2.8,2.8);
\draw[gmE] (2.8,0) rectangle (5.6,2.8);
\foreach \x in {0,2.8}{
 \begin{scope}[shift={(\x,0)}]
 \draw[gmE] (0,0)--(2.8,2.8) (0,2.8)--(2.8,0);
 \node[pwpole] at (1.4,1.4) {};
 \end{scope}
}
\foreach \x/\y in {.4/1.87,.84/.46,2.23/1.1,1.91/2.47,3.14/.92,4.08/.24,4.61/2.24,5.21/1.36}{
  \node[gmV] at (\x,\y) {};
}
\node[gmPanel] at (2.8,-.88) {(a) Two cells and their triangles};
\begin{scope}[shift={(7.55,0)}]
\draw[kmGuide,dashed] (0,0) rectangle (5.6,2.8);
\draw[kmGuide,dashed] (2.8,0)--(2.8,2.8);
\draw[gmHl] (1.4,-.38)--(5.98,-.38)--(5.98,3.18)--(-.38,3.18)--(-.38,1.4);
\draw[gmE] (-.38,1.4)--(.47,1.4) (2.33,1.4)--(3.27,1.4) (5.13,1.4)--(5.98,1.4);
\foreach \x in {0,2.8}{
 \begin{scope}[shift={(\x,0)}]
 \draw[gmE] (1.4,-.38)--(1.4,.47) (1.4,2.33)--(1.4,3.18);
 \draw[kmGuide] (1.4,.47)--(1.4,2.33) (.47,1.4)--(2.33,1.4);
 \draw[gmE] (1.4,.47)--(2.33,1.4)--(1.4,2.33)--(.47,1.4)--cycle;
 \node[pwpole] at (1.4,1.4) {};
 \foreach \u/\v in {1.4/.47,1.4/2.33,.47/1.4,2.33/1.4}{\node[gmV] at (\u,\v) {};}
 \end{scope}
}
\foreach \x/\y in {1.4/-.38,4.2/-.38,5.98/1.4,4.2/3.18,1.4/3.18,-.38/1.4}
 {\node[gmSetV] at (\x,\y) {};}
\node[gmLabel,anchor=east] at (-.46,1.4) {\(-\mathbf{1}\)};
\node[gmPanel] at (2.8,-.88) {(b) The diagram};
\end{scope}
\end{tikzpicture}
\caption{(a) A fan subdivides each cell into four triangles. The left cell is shaded. Black dots are input points and white disks are fan apices. (b) Each triangle gives one ordinary vertex (black dot) joined by a gray edge to its center, drawn at the fan apex (white disk). Black edges match entries of adjacent triangles or of a triangle and a dummy vertex. The six dummy vertices (orange) form a path (red) ending at the source, whose outgoing vectors sum to \(-\mathbf 1\).}\label{fig:diagram}
\end{figure}

\subsection{Small certificates of exact coverage}\label{sec:coverage}

We need each triangle to identify its points using just three matching entries. The usual ray crossing test gives a sum of three vectors, one per side. Reversing a side negates its vector, so shared sides will cancel in pairs. For a directed segment \(a b\) define its vector \({\mathbf f}_{ab}\) on input points by the signed number of crossings of the rightward horizontal ray from each point. Use the half-open convention. At \(x\) count \(+1\) if
\[
 a_y\le x_y<b_y,\qquad \det(b-a,x-a)>0,
\]
count \(-1\) if \(b_y\le x_y<a_y\) and the determinant is negative, and otherwise count zero. Then \({\mathbf f}_{ba}=-{\mathbf f}_{ab}\). For the three counterclockwise edges of a triangle their sum gives the indicator vector of points inside it, as long as no input point is on an edge. This follows by intersecting the horizontal line with the convex triangle, with the half-open rule handling vertices. For the rectangle the analogous sum is the all-ones vector \(\mathbf{1}\).

For example, take the counterclockwise triangle with vertices \((0,0),(4,0),(0,4)\). For the points \((1,1),(-1,1),(4,1)\) the bottom, diagonal and left sides give the vectors
\[
                  (0,0,0),\qquad (1,1,0),\qquad (0,-1,0).
\]
The second ray crosses twice in opposite directions. Only the first point contributes to the sum, which is \((1,0,0)\).

\paragraph{Enumerating signs.}
To list the possible vectors we need to enumerate signs of affine forms in fixed dimension. Bai, Fomin and Xu~\cite[Lemma~6]{BFX} use a related computation for hyperplanes through the origin. We give the affine version, also used in \cref{lem:joint}. For \(h\) affine hyperplanes in \(\Rbbb^r\) there are at most \(\sum_{i=0}^r\binom hi\) full-dimensional regions. Indeed, on inserting a new hyperplane, each region split by it gives a distinct region of the arrangement restricted to that hyperplane. Induction on \(h,r\) gives the bound, with coincident hyperplanes skipped.

Insert the hyperplanes in sequence. For each feasible strict sign pattern try both signs of the new form. Test each system by Fourier--Motzkin elimination, removing one variable at a time. Require every strict lower bound on that variable to be less than every strict upper bound and retain all inequalities independent of it. To recover a solution take a midpoint of the extreme bounds, a value one unit beyond the extreme bound on the only bounded side, or zero for an unrestricted variable. In fixed dimension the number of inequalities is polynomial in \(h\). For rational coefficients the bit length of a sample is polynomial in the maximum bit length of a coefficient, since each elimination and recovery step uses a bounded number of arithmetic operations per new coefficient or coordinate.

\paragraph{The list of vectors.}
The vector \(\mathbf f_{ab}\) depends only on the positions of the endpoint heights among the input heights and on the signs of an affine form in the point coordinates. There is a list \(\Fcal\) of \(n^{O(1)}\) vectors, computable in polynomial time, containing all such segment vectors and their negatives. Enumerate the threshold comparisons on the ordinates of the input points for both endpoints. To test the signs of the determinant, enumerate two disjoint open halfplane subsets for its positive and negative sets. Use zero on the remaining points. All strict halfplane subsets occur in full-dimensional regions of the arrangement in the three-dimensional space of affine coefficients. In fact a small change of the constant term excludes all points on the line while preserving the other signs. We may use different changes for the two subsets. The cancellation proof below works for arbitrary vectors. It therefore permits extra patterns that do not come from any segment. Include zero, \(\pm\mathbf{1}\), and the indicators of initial ordinate intervals and their negatives. Such an interval consists of the input points strictly below a given height.

\paragraph{Accounting for the boundary.}
We want one vertex to supply the vector \(-\mathbf 1\) so that the remaining vectors sum to \(\mathbf 1\). Give each directed incidence of an edge between ordinary vertices an outgoing vector. On triangle vertices use the crossing vectors in counterclockwise triangle order, so internal edges have opposite outgoing vectors. On a dummy vertex use the negative of its attached triangle vector on that edge. Send along the dummy path the cumulative sum of rectangle crossing vectors so far, with its opposite at the receiving endpoint. These sums belong to \(\Fcal\). The bottom and top horizontal sides give zero, the right side contributes successive initial ordinate intervals, and the left side gives zero for the rightward ray. Thus the sum of outgoing vectors at every ordinary vertex equals its triangle indicator (zero for a dummy), except that the last dummy has sum \(-\mathbf{1}\).

\subsection{The initial catalogue}\label{sec:initialcatalogue}

For a triangle vertex use at most three matching entries from \(\Fcal\), with negation as the opposite operation. Use as labels all lists for which the sum is a binary vector \(I\). Include one center entry equal to the sum of the squared distances from the points indexed by \(I\), as a function of the center. Use source count zero. For a dummy take at most three matching entries with sum zero and source count zero, or with sum \(-\mathbf 1\) and source count one. It has no center entry. Every initial label has constant cost zero and center count zero. This is a catalogue of polynomial size.

\begin{lemma}\label[lemma]{lem:initial}
Every feasible diagram over the initial catalogue has cost at least \(\opt_k(P)\). There is a planar feasible diagram of cost \(\opt_k(P)\) with at most \(20k\) ordinary vertices.
\end{lemma}
\begin{proof}
\emph{Every feasible diagram gives a partition.} Sum the vector equations over all ordinary vertices. Matched entries cancel, and exactly one dummy supplies \(-\mathbf 1\) by the source count. Hence \(\sum I=\mathbf 1\). The binary vectors \(I\) partition the point indices. Assigning center entries assigns the corresponding sets exactly once. Minimization at the centers gives the exact cluster costs.

\emph{Some optimum has a small planar diagram.} Use the fan triangles and the dummies above. Their matching entries are the crossing vectors just described. Assign each triangle to the center of its cell. This is a planar diagram attaining the optimum. If the clipped Voronoi diagram has \(n_v\) vertices and \(n_e\) edges, Euler's formula gives \(n_e=n_v+k-1\), and \(2n_e\ge3n_v-4\). Thus \(n_e\le3k+1\). There are at most \(2n_e\) triangles and \(n_e\) dummies, proving the bound.
\end{proof}

\paragraph{Two invariants for the algorithm.}
All later labels are descriptions of pieces of earlier diagrams. \emph{Expansion} replaces each occurrence of a new label by its stored piece. Whenever we replace a catalogue, every feasible diagram over the new catalogue expands to a feasible diagram over the preceding one, with no greater cost. All counts are preserved when the explicit centers in an expansion are included. Each center that survives a replacement has the same sum of quadratic terms before and after expansion. The expansion need not be planar.

For at least one sequence of replacements there will always be a planar feasible diagram attaining \(\opt_k(P)\). We call such a diagram a \emph{witness}, subject to the restrictions on marks and weighted degrees in \cref{sec:degrees}. These two assertions have different roles. Expansion ensures that no answer is too small. The planar witness ensures that some answer is small enough.
\section{Compressing the catalogue}\label{sec:solver}

The algorithm repeats one operation. It groups parts of a diagram into blocks, then replaces each block by a label. A new label can have many more possible values than an old one. Compression is useful only if fewer labels suffice to describe an optimum. We measure this trade-off by the maximum weight \(D\) of a label and the total weight \(M\) of the labels in one planar description.

We first state the compression lemma and derive the algorithm from it in \cref{sec:finaldiagram}. The rest of the section proves the lemma. We adapt the partition, grouping and averaging arguments of Bai, Fomin and Xu~\cite[Section~3.1.1 and Lemmas~12--13]{BFX}. Our replacements must give a catalogue to which we can apply the same arguments again.

\subsection{Weights and counts}\label{sec:degrees}

Let \(d=n^{C_0}\) for a sufficiently large absolute integer \(C_0\). A weight \(w\) allows us to choose among roughly \(d^w\) labels. An entry of length \(b\) can take at most \(d^b\) values. Adding these bounds on logarithms accounts for independent choices. We use integer label weights and entry lengths, with a minimum value \(L_0=10^9\) so that rounding a weight up adds a negligible fraction. A label has a weight \(w\ge L_0\) and each of its entries has a length at least \(L_0\). Matching entries with opposite symbols have the same length. A center entry is marked as either \emph{free} or \emph{bounded}. Each label has at most two free entries. Initially it has at most one. Later we combine all contributions of a block to each of at most two external centers. Either kind can be assigned to any center. In a witness each center receives entries of only one kind. We call a center receiving bounded entries a \emph{factor}. It can be evaluated by a table of costs indexed by the terms of its entries. The other centers are called \emph{free centers}. We can leave their coordinates as variables when comparing labels. Only the witness needs the restriction on mixing marks at a center and the degree bound on factors below. Feasibility is still given by \cref{def:diagram}.

For a label at an ordinary vertex \(v\), let \(f_v\) be the total length of its matching entries and bounded center entries, and \(g_v\) the total length of its free center entries. At a center \(u\) write \(d_u\) for its weighted degree, the sum of the lengths there. We use an upper bound \(D\) on the label weights and entry lengths, and require
\begin{equation}\label{eq:vertexbound}
       f_v\le w_v,\quad g_v\le 2w_v,\quad w_v\le D,\qquad
                           d_u\le D\text{ for factors of the witness}.
\end{equation}
For a witness let the \emph{ordinary weight} of a set be the sum of \(w_v\) over its ordinary vertices. Let \(M=\sum_v w_v\) be the ordinary weight of the whole witness. The sum of the \(d_u\) is at most \(M\) at factors and at most \(2M\) at free centers. Omit empty centers. Closed choices have no weight. Maintain at most one cheapest closed choice for each pair of counts. Dropping a more expensive choice does not change the optimum.

Each replacement advances the recursion by one level. At every level we impose two \emph{catalogue bounds}, with \(\delta=10^{-7}\). The small difference between \(w\) and \((1-\delta)w\) leaves room for choices of marks, signs and other data when we form entries.
\begin{enumerate}
\item The whole catalogue has at most \(d^{(1-\delta)w}\) labels of each weight \(w\).
\item For each length \(b\) there are at most \(d^b\) possible entries, counting all marks, symbols and terms over the whole catalogue.
\end{enumerate}
We discard choices with source count above one or center count above \(k\). A term arising on a center entry is a sum of individual squared distances. In a feasible diagram, expansion to the initial catalogue preserves the total quadratic at each surviving center. By \cref{lem:initial} its coefficient \(a\) is the size of a cluster of input indices, at most \(n\). In the construction we discard any new center entry whose coefficient \(a\) in \eqref{eq:quadratic} exceeds \(n\). No entry in a witness requires such a value. In particular, whenever we add terms sent to the same center to form a single entry, called an \emph{aggregate}, we test its coefficient immediately.

In the initial catalogue all entries have length \(L_0\), all centers are free, and \(w_v=D=3L_0\). By \cref{lem:initial} we may start with the bound \(M\le60L_0k\). Both catalogue bounds hold for sufficiently large \(C_0\).

\begin{lemma}\label[lemma]{lem:solver}
Consider a catalogue obtained from the initial catalogue in the parameter range specified below. One can construct a family of catalogues in \(n^{O(D)}\) operations, indexed by the scales \(s\) in \eqref{eq:scales}, with
\[
                            D'=1850sD .
\]
They satisfy the two catalogue bounds and the label bounds in \eqref{eq:vertexbound}. Every feasible diagram over any of these catalogues expands to a feasible diagram over the old one with no greater cost. If the old catalogue has a witness with \(M>D\), then for some \(s\) the new catalogue has a witness satisfying \eqref{eq:vertexbound} and
\begin{equation}\label{eq:potential}
                       M'(D')^{1/28}\le M D^{1/28}.
\end{equation}
\end{lemma}

We apply the lemma only with \(D\le60L_0k\) and for at most \(1+\lceil\log_2(60L_0k)\rceil\) consecutive replacements. The output bound \(D'\) can be as large as \(1850\cdot2^{250}\cdot60L_0k\). These bounds ensure that all lengths and level indices have polynomially many possible values in \(n\).

\subsection{From compression to the algorithm}\label{sec:finaldiagram}

\begin{proof}[Proof of \cref{thm:upper} using \cref{lem:solver}]
Start with \(D=3L_0\) and integer budget \(M_0=60L_0k\). At each call enumerate all diagrams of ordinary weight at most \(b=\min\{M_0,D\}\). For fixed weights the label lists give at most \(d^b\) choices. Enumerate all weights, pairings among at most \(3b\) entries and assignments to at most \(k\) centers, and minimize the quadratics. For closed choices tabulate the cheapest combination for each pair of counts by addition in order of increasing count sum, omitting choices with both counts zero. Check feasibility using this table. This takes \(n^{O(1+b)}\) operations, since \(b=O(k)\).

If \(M_0>D\), also construct all catalogues of \cref{lem:solver} and recurse on each with
\[
             M'_0=\left\lfloor M_0(D/D')^{1/28}\right\rfloor .
\]
The test for \(a\le M'_0\) at a nonnegative integer \(a\) is \(a^{28}D'\le M_0^{28}D\). Return the cheapest solution over the enumeration and all recursive calls, expanding each recursive solution. Return cost \(+\infty\) if there are none. A witness of weight \(M\le M_0\) is covered by the enumeration for \(M\le D\), or retained in some child by \eqref{eq:potential}. Every feasible solution expands to one in the initial catalogue. Thus \cref{lem:initial} gives correctness.

Since \(b^{29/28}\le M_0D^{1/28}=O(k)\) by induction, each call takes \(n^{O(k^{28/29})}\) operations apart from recursion. The depth is \(O(\log(2k))\) as \(D\) at least doubles. Constant branching gives polynomially many calls. Each expansion of a label uses polynomially many vertices by the bounded branching and logarithmic depth of the construction in \cref{lem:piece}. Even full expansion takes only \(n^{O(\log(2k))}\) operations. Keep the realizing choices to recover the partition and compute its means.

\paragraph{Bit complexity.}
For rational inputs each center term is a sum over at most \(n\) point occurrences by the test on aggregates. Even in a partial realization the sum minimized at a center therefore uses polynomially many occurrences. Division by a count enters only the constant cost. A common denominator for stored terms and costs is the square of the product of the input denominators times the factorial of a polynomial bound on the counts. Its bit length is polynomial in \(\ell\). Repetition of earlier choices adds at most \(O(\log n)\) bits to a magnitude bound per level. Use reduced fractions. Arrangement samples also have polynomial bit length by \cref{sec:coverage} and are never reused as coefficients. This gives the claimed polynomial bit overhead.
\end{proof}

We now prove \cref{lem:solver}. The planar witness is used only to show that a suitable partition exists. The algorithm generates the possibilities for one block at a time.

\subsection{A separator with vertex masses}\label{sec:cut}

We use mass to measure what remains inside a piece and cost to measure what must be described along the cut. Aleksandrov, Djidjev, Guo and Maheshwari~\cite{ADGM} study planar partitions with both vertex weights and costs. Bai, Fomin and Xu~\cite[Lemma~5]{BFX} state a version with unit masses. We give a proof for the constant used here. A first cut separates distance bands, and a second cut uses a tree decomposition within each band.

\begin{lemma}\label[lemma]{lem:weighted}
Let a planar graph have nonnegative vertex masses \(m_v\), nonnegative costs \(\nu_v\), and let \(S>0\). There is a vertex set of cost at most
\begin{equation}\label{eq:weightedsep}
        2\sqrt{3\left(\sum_v m_v\right)
                         \left(\sum_v\nu_v^2\right)/S}
\end{equation}
whose deletion leaves components of mass at most \(S\). If \(\sum_v m_v\le(j+1)S\) for an integer \(j\ge1\), the cost can be bounded by
\begin{equation}\label{eq:discretesep}
                       2\sqrt{3j\sum_v\nu_v^2}.
\end{equation}
\end{lemma}
\begin{proof}
Delete vertices of cost zero for free. Write \(m=\sum_v m_v\) and \(q=\sum_v\nu_v^2\) on the remaining graph. If \(m=0\) we are done. Fix \(r>0\). In each connected component choose a root and let \(\operatorname{dist}(v)\) be the least total vertex cost on a path from the root to \(v\), including both endpoints. Give \(v\) the interval \([\operatorname{dist}(v)-\nu_v,\operatorname{dist}(v)]\). The intervals of adjacent vertices intersect, by the shortest path inequalities. Delete all vertices whose intervals meet \(x+r\Zbbb\) for a common \(x\in[0,r)\). A uniform choice of \(x\) deletes \(v\) with probability at most \(\nu_v/r\). Thus we can choose \(x\) with total cost at most \(q/r\). The surviving intervals lie in open bands of width \(r\), with no edges between distinct bands.

\paragraph{A tree of bags for one band.}
Consider the vertices of one original connected component in a nonempty band \((a,a+r)\). Choose a shortest path tree. In the original component contract the vertices with \(\operatorname{dist}(v)-\nu_v\le a\) to one vertex of cost zero if this set is nonempty. The set is connected, since it is closed under taking predecessors in the tree. Discard vertices outside the band other than the contracted vertex. For a surviving vertex each predecessor on the way to the root either survives in the same band or belongs to the contracted set. Thus the resulting graph has a rooted spanning tree in which each root path has total vertex cost at most \(r\). Indeed the path cost after contraction is the difference between \(\operatorname{dist}(v)\) and the distance of the last contracted predecessor. This latter distance equals the left endpoint of the first surviving interval on the path and exceeds \(a\). If the contracted set is empty, then \(a<0\) and the original root paths have cost below \(a+r\).

Simplify loops and parallel edges. For a graph on at most two vertices use a single bag. Otherwise augment the embedded graph to a triangulation on the same vertices, retaining the spanning tree. One can repeatedly join nonadjacent vertices on a common face. At a cut vertex two consecutive edges leading into different components after its removal permit such a join. In a 2-connected graph a face of length at least four has a missing diagonal, since two alternating diagonals cannot both lie outside the face.

The dual edges corresponding to edges outside the spanning tree form a tree on the faces. Indeed the boundary of a nonempty proper set of faces is nonempty and has even degrees, so some boundary edge lies outside the spanning tree. Euler's formula gives the edge count. At each face take as a bag the vertices on the three tree paths from its corners to the root. This covers every vertex and edge. The bags containing a vertex \(v\) correspond to the faces incident to its rooted subtree. These faces are connected in the dual tree, by induction from the leaves. In cyclic order at \(v\), consecutive faces are joined across each edge outside the tree. For an edge to a child, the two faces are connected through the faces at that child's subtree by induction. Only the edge to the parent may leave a gap. Restricting the bags to the surviving vertices in the band therefore gives a tree decomposition with bag costs at most \(3r\).

\paragraph{Cutting the trees.}
Assign the mass of each surviving vertex to one bag containing it. Root each tree of bags and process its nodes after their children. At a node sum the assigned mass and the remainders passed by its children. If this exceeds \(S\), select the bag and pass zero to its parent. Otherwise pass that sum. Every component of the tree after removing the selected nodes has assigned mass at most \(S\). Each selection accounts for more than \(S\) mass disjoint from all other selections, so there are strictly fewer than \(m/S\) selections in all bands together.

Delete the graph vertices in the selected bags. All bags containing a surviving vertex are in one remaining tree component. Adjacent surviving vertices have a common bag. Thus each remaining graph component has mass at most \(S\). The cost is at most \(q/r+3rm/S\). Taking \(r=\sqrt{qS/(3m)}\) proves \eqref{eq:weightedsep}. Under the extra assumption there are at most \(j\) selections since the inequality is strict. The bound \(q/r+3rj\) with \(r=\sqrt{q/(3j)}\) gives \eqref{eq:discretesep}.
\end{proof}

\subsection{Identifying simultaneous affine minima}\label{sec:rep}

Suppose several pieces have the same external centers. For each position of the centers we can choose a cheapest realization of each piece independently. We need a list of tuples that works for \emph{all} positions. Once we fix the number of points sent to each center, the alternatives for a piece have a common quadratic part by \eqref{eq:quadratic}. We can therefore compare their affine parts.

An \emph{envelope} is the minimum of a nonempty finite list of affine functions on \(\Rbbb^r\). Identify identical functions within each list. The \emph{cell} of a function is the open set where it is strictly smaller than every other function in its list. The closures of the nonempty cells cover the space, since the complement of the equality hyperplanes is dense. We can thus discard functions with empty cells without changing the envelope.

\begin{lemma}\label[lemma]{lem:joint}
Let \(m\ge1\) nonempty lists of affine functions on \(\Rbbb^r\) have envelopes \(F_1,\ldots,F_m\), with \(N(F_i)\) nonempty cells in list \(i\). Each tuple of simultaneous strict minima can be assigned a distinct record consisting of at most \(r\) list indices and the minimizing function at each of those indices. In particular, the number \(T\) of such tuples satisfies
\begin{equation}\label{eq:shorttuple}
        T\le \sum_{\substack{I\subseteq\{1,\ldots,m\}\\ |I|\le r}}
                         \prod_{i\in I} N(F_i).
\end{equation}
For fixed \(r\) we can find all these tuples in time polynomial in the total list size. At every point at least one of the tuples consists of minimizers, possibly tied there.
\end{lemma}
\begin{proof}
Enumerate the full-dimensional regions of the arrangement comparing functions within each list, omitting comparisons with constant outcome. Use the algorithm in \cref{sec:coverage}. Keep the tuple of strict minima in each region, with one witness point for each distinct tuple. Every strict tuple persists on an open set and occurs in the enumeration. These tuples suffice everywhere by continuity. When \(r=0\) there is one tuple, so the empty record suffices. Suppose \(r\ge1\).

For each cell take the convex hull of the chosen witnesses in it. Each nonempty hull is compact and contained in its cell. The hulls of a tuple have a common point, its witness. Their intersection has a unique point nearest the origin. If this is the origin it already identifies the tuple. Otherwise let \(z\) be this point and add the open ball centered at the origin of radius \(\|z\|\). The intersection is now empty. By Helly's theorem the ball and at most \(r\) hulls already have empty intersection, since all the hulls together meet. The selected hulls still contain \(z\) and their intersection misses the ball. By uniqueness their nearest point is again \(z\), which lies in all the original strict cells. Recording their indices and functions determines the tuple, proving \eqref{eq:shorttuple}.
\end{proof}

\subsection{Partitioning a witness}\label{sec:partition}

Work in a fixed witness of ordinary weight \(M\). Put
\begin{equation}\label{eq:scales}
 s=64\cdot2^i,\quad 0\le i<240,\quad
 S=sD,\quad B=400,\quad G=1400,\quad R=1850 .
\end{equation}
The weight bound at the next step is \(D'=RS\).

Partition the free centers into classes \(T_0,T_1,H\). Require \(d_u\le S\) on \(T_0\) and \(d_u\le RS\) on \(T_1\). Write
\[
 Q=\sum_{u\in T_0}d_u(d_u+16D),\qquad
 P_1=\sum_{u\in T_1}d_u,\qquad h=|H|.
\]
The three terms \(Q,P_1,h\) measure the costs of three different treatments.
\begin{itemize}
\item A center in \(T_0\) participates in the separator calculation. Its degree enters \(Q\) quadratically, so this is inexpensive at small degrees.
\item A center in \(T_1\) stays outside the pieces. We record each incoming term once. The total length is \(P_1\).
\item A center in \(H\) also stays outside, but we keep its two coordinates as variables. After grouping the pieces we pay mainly for the number \(h\) of such centers.
\end{itemize}

Delete \(H,T_1\) temporarily. Simplify loops and parallel edges for separator arguments, retaining all original incidences for the counts. At an ordinary vertex \(v\) let \(g_v^0\) be the sum of the lengths of entries going to \(T_0\). Give the remaining vertices costs
\[
   \nu_v=\max\{w_v,2(f_v+g_v^0)\} \text{ at an ordinary vertex},\qquad
   \nu_u=d_u \text{ at a center}.
\]
The factor two allows a cut edge to leave a record at each end. All costs are at most \(S\), since \(6D\le S\).

We bound the sum of the squares of the costs. At a vertex of weight \(w_v\le D\), we have \(f_v\le w_v\) and \(g_v^0\le2D\), so
\[
             (f_v+g_v^0)^2\le D w_v+4D g_v^0.
\]
The factors contribute at most \(DM\), since their costs sum to at most \(M\) and each is at most \(D\). At ordinary vertices use \(\nu_v^2\le w_v^2+4(f_v+g_v^0)^2\) and sum, using \(\sum_v w_v^2\le DM\) and \(\sum_v g_v^0=\sum_{u\in T_0}d_u\). Adding the center costs squared gives
\begin{equation}\label{eq:costsum}
                   \sum_v \nu_v^2\le 6DM+Q .
\end{equation}

\paragraph{Pieces and records.}
Initially the \emph{boundary factors} are the centers in \(T_1\). Each time we take a separator, move its centers to the boundary factors. Each boundary factor has degree at most \(RS\). Each ordinary separator vertex forms a singleton \emph{piece}, and each remaining connected component forms a piece. We may split a piece again by the same rule. Adjacency to \(H\) always refers to the original edges in the witness.

A \emph{record} specifies what a piece must exchange with the rest of the diagram, apart from its contributions to the centers in \(H\). We will minimize at internal centers before replacing the piece. If one of those centers receives a term from outside, the record must require that exact term from its supplier. This explains the second rule below. Each record entry keeps its length.
\begin{enumerate}
\item A pair of matching entries between distinct pieces gives one entry in each record, with opposite symbols.
\item An edge from an ordinary vertex of one piece to a center inside a second piece gives a matching entry in each record. The new symbols have opposite signs and specify the same quadratic term. The positive sign denotes the ordinary endpoint, the negative sign the piece using the term at its internal center. The key consists of the current level, the old length and the quadratic term. The opposite operation changes just the sign. Both entries have the old length.
\item An edge to a boundary factor gives one bounded center entry in the ordinary vertex's piece, with the same term and length as before.
\end{enumerate}
Edges to \(H\) use no record entries. The third rule charges only once for a term at a boundary factor. \Cref{fig:compression} shows the three rules. We add a small amount \(\eta\) to each record length so that even an empty record contributes to the bound on the number of pieces.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=.98cm,y=.88cm,
    boundary/.style={rectangle,inner sep=0pt,minimum size=6pt,draw=black,fill=gmSetColor},
    component/.style={gmShade,rounded corners=3pt},
    tag/.style={fill=white,inner sep=1.2pt,font=\scriptsize}]
\coordinate (u) at (2.48,4.35);
\coordinate (v) at (2.48,-.27);
\path[component] (1,1.00) rectangle (2.29,3.15);
\path[component] (2.62,1.00) rectangle (3.94,3.15);
\path[component] (5.25,1.00) rectangle (6.46,3.15);
\draw[gmE,dashed,rounded corners=5pt] (.78,.75) rectangle (4.16,3.4);
\node[anchor=west] at (4.19,3.42) {\(A\)};
\draw[gmE] (0,2.1)--(1.35,2.1) (1.35,2.1)--(1.72,2.77)--(u)--(3.3,2.77)
  (1.35,2.1)--(1.8,1.39)--(v)--(3.01,1.39)
  (1.35,2.1)--(1.94,2.1)--(3.03,2.1)--(3.3,2.77)
  (3.01,1.39)--(3.03,2.1)--(3.57,1.39)
  (3.3,2.77)--(5.82,2.77)--(5.82,1.39)--(3.57,1.39);
\node[boundary] at (0,2.1) {};
\foreach \x/\y in {1.35/2.1,1.72/2.77,1.8/1.39,3.3/2.77,3.03/2.1,3.01/1.39,5.82/2.77,5.82/1.39}
   \node[kmBlack] at (\x,\y) {};
\foreach \x/\y in {1.94/2.1,3.57/1.39} \node[pwpole] at (\x,\y) {};
\foreach \a in {u,v} \node[kmTerminal] at (\a) {\(\a\)};
\node[tag] at (4.69,2.77) {(1)};
\node[tag] at (4.69,1.39) {(2)};
\node[tag] at (.43,2.1) {(3)};
\node[gmPanel] at (3.22,-1.08) {(a) Pieces and their records};
\begin{scope}[shift={(8.04,0)}]
\coordinate (a) at (2.18,2.1);
\coordinate (b) at (5.32,2.1);
\draw[gmE] (0,2.1)--(a) (2.18,4.35)--(a)--(2.18,-.27);
\draw[gmE] (a) to[bend left=33] (b);
\draw[gmE] (a) to[bend right=33] (b);
\node[boundary] at (0,2.1) {};
\node[kmTerminal] at (2.18,4.35) {\(u\)};
\node[kmTerminal] at (2.18,-.27) {\(v\)};
\node[kmBlack] at (a) {};
\node[kmBlack] at (b) {};
\node[anchor=south east] at (2.14,2.17) {\(A\)};
\node[tag] at (3.75,2.83) {(1)};
\node[tag] at (3.75,1.37) {(2)};
\node[tag] at (.95,2.1) {(3)};
\node[gmPanel] at (2.68,-1.08) {(b) One vertex per block};
\end{scope}
\end{tikzpicture}
\caption{A compression step. The dashed block \(A\) contains two shaded pieces. The third piece forms a separate block. The numbered edges represent a matching pair (1), a term sent to a center inside another piece (2), and a term at a boundary factor (3). After compression (2) becomes a matching pair. The contributions to \(u,v\in H\) are combined at each block and remain functions of their positions.}\label{fig:compression}
\end{figure}

\begin{lemma}\label[lemma]{lem:cut}
Let \(r_P\) be the total length of the record of a piece \(P\). For \(\eta=10^{-8}\) put \(u_P=r_P+\eta\) and \(U=\sum_P u_P\). We can form pieces with
\[
                \sum_{v\in P}\nu_v^2\le S^2,\qquad r_P\le BS .
\]
Each piece has at most two distinct neighbors in \(H\). Moreover,
\begin{equation}\label{eq:wgt}
 U\le \left(1+\frac{3.47}{B/2-6.94}\right)
       \left(P_1+2\sqrt{3}\,\frac{6DM+Q}{S}+24hS\right)+4\eta M .
\end{equation}
\end{lemma}
\begin{proof}
We cut in three stages. The first controls the sum of squared costs, the second separates pieces with many neighbors in \(H\), and the third shortens long records. We first relate the cost of a cut to the increase in total record length.

Before the first separator the components have total record length \(P_1\). Each separator increases this sum by at most its cost. Indeed, any newly cut edge of the first two record types has an ordinary separator endpoint. Its two entries cost twice the length, covered by \(2(f_v+g_v^0)\) there. A term at a center moved to the boundary costs just its length, covered by the center cost. If such a term was already supplied from a different piece, its supplying entry merely changes kind and the receiving entry disappears. Thus record lengths in other pieces do not increase.

\paragraph{Bounding the sum of squares in a piece.}
Use \cref{lem:weighted} with costs \(\nu_v\), masses \(\nu_v^2\) and mass bound \(S^2\). By \eqref{eq:costsum} the cost is at most
\begin{equation}\label{eq:cut}
                       2\sqrt3\,\frac{6DM+Q}{S}.
\end{equation}
The mass bound holds also for each ordinary separator vertex on its own.

\paragraph{Pieces with at least three neighbors in \(H\).}
For every nonsingleton piece with at least three neighbors in \(H\), use \cref{lem:weighted} to split it with mass bound half its mass. For a piece of mass \(m\) this costs at most \(2\sqrt3\sqrt m\) by \eqref{eq:discretesep} with \(j=1\). Repeat on the new pieces that still meet the same conditions. At every depth the pieces being split are disjoint and connected. Contracting them and retaining one edge per adjacency with \(H\) gives a planar bipartite graph, so there are at most \(2h\) such pieces by the planar bipartite edge bound. At depth \(i\), starting with \(i=0\), each has mass at most \(S^2/2^i\), since singleton pieces are never split in this stage. The process terminates because all costs are positive. The total additional cost is at most
\[
             2h\cdot 2\sqrt3\,S\sum_{i=0}^{\infty}2^{-i/2}<24hS
\]
when \(h>0\), and zero otherwise. Only ordinary vertices can be adjacent to \(H\), and each has at most two free entries.

\paragraph{Shortening records.}
Finally split any piece with \(r_P>BS\). Give each vertex mass equal to the length of the current record entries at it. Use costs \(\nu_v\) and the mass bound \(r_P/2\). By \eqref{eq:discretesep} with \(j=1\) this costs at most \(2\sqrt3 S<p_0 S\) for \(p_0=3.47\). The sum of the new record lengths is at most \(r_P+p_0 S\), and each new record has length at most \(r_P/2+p_0 S\). Indeed the surviving components have old record mass at most \(r_P/2\), and an ordinary separator vertex has total entry length at most \(3D\). No new piece can acquire a neighbor in \(H\) absent from the piece being split.

Put \(b_0=(B/2+p_0)S\) and consider \(\sum_P\max\{0,r_P-b_0\}\). Each split decreases this sum by at least \((B/2-2p_0)S\). If at least two children contribute positive terms, their total contribution is at most \(r_P+p_0 S-2b_0\). With just one it is at most \(r_P/2+p_0 S-b_0\). With none, the entire term \(r_P-b_0\) disappears. The initial value for this stage is at most the total record length then. Thus this stage increases that length by a factor of at most \(1+p_0/(B/2-2p_0)\). There are at most \(M\) ordinary vertices, \(M\) factors and \(2M\) free centers, since each nonempty vertex has weight or weighted degree at least one. Hence there are at most \(4M\) pieces. Adding \(\eta\) per piece proves \eqref{eq:wgt}.
\end{proof}

\subsection{Grouping the pieces}\label{sec:merge}

Restore \(H\) and the boundary factors and contract each piece. Simplify parallel edges, keeping all their data. A block \(A\) of pieces has weight \(u_A=\sum_{P\in A}u_P\). Write \(j_A\) for its number of distinct neighbors in \(H\).

\begin{lemma}\label[lemma]{lem:merge}
We can partition the pieces into blocks with \(u_A\le(B+G+1)S\) and \(j_A\le2\). Every piece with no neighbor in \(H\) forms a block by itself. Identifying each block to one vertex preserves planarity, and
\begin{equation}\label{eq:neighbors}
             \sum_A j_A\le6h+\frac{2U}{GS}.
\end{equation}
\end{lemma}
\begin{proof}
Set aside each piece with no neighbor in \(H\) as a singleton block. Temporarily keep only \(H\) and the paths through pieces having two neighbors there. Suppress the middle vertices to obtain a plane multigraph on \(H\). Here and below, emptiness of a face refers only to this multigraph. Start with one class per edge. When two representative edges bound an empty face of length two, merge them, drawing the new representative in the strip they occupy. Each class occupies a strip between its extreme paths, possibly a single path. A merger adds the empty disk between the facing extreme paths to the two strips. Thus each class is consecutive at both ends in opposite orders. If both sides are empty, use only one for the merger.

For a connected graph on at least three vertices with no remaining empty digon, Euler's formula gives at most \(3h-6\) edges since a single bridge cannot bound a face by itself. For several components, join them by bridges across common faces. Let \(l\) be the original number of isolated vertices and \(b\) the number of added bridges. No empty digon is created, and \(b\ge l\) if any edge was present. Thus the number \(e\) of classes satisfies \(2e+l\le6h\). The edgeless case and \(h\le2\) satisfy this directly.

Remove the added bridges and restore the original paths and the one-neighbor pieces in their cyclic orders at \(H\). Assign each maximal run of one-neighbor pieces to an adjacent class if there is one. A run between two successive paths in the same class is assigned to that class. At an isolated vertex the whole run forms a group by itself. For a class order the members consecutively at one end. Between two successive members insert the runs at their two ends in turn, each ordered from the preceding member towards the next. At either extreme of the list insert the assigned end runs there, in the order towards the first member or away from the last member. Use a run joining both extremes only once.

We may draw auxiliary edges between consecutive piece neighbors of each vertex of \(H\) in the full drawing, close to the two edges in their intervening sector. In each group, a consecutive segment containing a two-neighbor piece is connected by these auxiliary edges. Indeed, the two runs between consecutive members give parallel paths, with an edge for an empty run. At the beginning of a segment, any suffix of a run reaches the next member. At its end, any prefix reaches the preceding member. A segment without a member consists of at most two parts of runs, which we can take as separate blocks, each with one neighbor.

End a segment as soon as its weight reaches \(GS\), keeping any nonempty final segment. Each weighs at most \(GS+BS+\eta\). Its blocks contribute at most two neighbors in total, or one for an isolated vertex. There are at most \(U/(GS)\) segments reaching the threshold. Shorter final ones contribute at most \(2e+l\) in total. Contracting the connected blocks and erasing unused auxiliary edges proves the lemma.
\end{proof}

\subsection{The cost of a piece as a function of the external centers}\label{sec:piece}

The sum of the squares of the vertex costs of a piece is at most \(S^2\). The sum of its ordinary weights could be much larger than \(S\), so we need a way of searching for a realization without guessing all its labels at once. We use a second separator argument. It gives a recursive algorithm with a fixed number of real parameters. At any depth we count the simultaneous choices of several calls. By \cref{lem:joint} these choices can be recovered from a bounded number of the calls. We then count the children of just those calls, applying the same observation again.

\paragraph{Realizations.}
Fix a record of length at most \(BS\), the two counts of a piece, and \(j\in\{0,1,2\}\) named external centers. The names are local to the block containing this piece. A piece can use any subset of them. Specify also the coefficient of \(\|z\|^2\) for the total contribution of the piece to each named center \(z\), using integers from \(0\) through \(n\). On the witness the terms at a center come from disjoint sets of input indices, so these bounds suffice. Records use only the old alphabet and its copies under the three rules in \cref{sec:partition}. In particular the term and length of a new negative matching entry must occur on an old center entry.

We call these data the \emph{specifications} of a piece. Fixing the quadratic coefficients lets us compare all choices by their affine parts. A \emph{realization} uses vertices of two kinds, each with a cost parameter \(c_v\) measuring the size of its description.
\begin{enumerate}
\item An ordinary vertex uses one old label, with \(c_v=w_v\). It contributes the counts and constant cost of that label.
\item An internal center uses a nonempty list of slots. Each slot specifies the term and length of an old center entry. The sum \(d_v\) of their lengths gives \(c_v=d_v\). This vertex contributes one to the center count and the minimum of the sum of the slot terms to the constant cost.
\end{enumerate}
Each vertex has \(c_v\ge L_0\) and total entry or slot length at most \(3c_v\). For the vertices of a witness piece \(c_v\le \nu_v\).

An old matching entry is paired with its opposite inside the piece or appears as the same entry in the record. An old center entry is matched to a slot of the same term and length, assigned to a named external center, or represented in the record by a new positive matching entry or a bounded center entry with that term and length. Only free center entries may be assigned to the named centers. Each slot without an internal match must be supplied by a new negative matching entry of the record with the indicated term and length. Either mark on an old center entry is allowed at an internal center. Require that every position, including each record position, is used exactly once and that the specified counts and coefficients are attained. Internal matches give the edges of the realization.

The cost is the sum of the constant costs and the terms assigned to the \(j\) names. Subtract the common quadratic part at these names. Each realization then gives an affine function of the \(2j\) real coordinates. We store the realization as well as this function, so its original constant cost and all the individual terms remain available.

\begin{lemma}\label[lemma]{lem:piece}
For fixed specifications as above we can compute in \(n^{O(D)}\) operations a finite list of realizations. At every position of the named centers its minimum cost is at most that of any planar realization with \(\sum_v c_v^2\le S^2\). If there is no such realization, an empty list is allowed. For any \(l\ge1\) nonempty output lists using the same \(r=2j\) real parameters, the number of tuples of simultaneous strict minima is at most
\begin{equation}\label{eq:piecebounds}
                     (l+1)^r d^{11.65 r\cdot 1.00001 S}.
\end{equation}
\end{lemma}
\begin{proof}
The search covers every planar realization within the squared cost bound. It may also generate other realizations. It computes the envelope during the search, retaining one realization for each function with a nonempty cell in the full parameter space.

\paragraph{Pending entries.}
A call has radius \(t\), the counts and quadratic coefficients still required, and a list of pending entries. Initially \(t=1.00001S\) and the pending entries are exactly the record. In later calls a pending entry may also require a match to a vertex already chosen. It then specifies the opposite of an old matching entry, a slot for an old center entry, or an old center entry for a slot, with the required symbol or term and length. It can only be satisfied by the prescribed kind of position at a vertex chosen in this call or below it. All pending entries and their data are given to the call.

Let \(P\) be the total pending length and put \(\varepsilon=10^{-9}\). Reject a call if \(P>t/\varepsilon\). At every radius allow the empty realization if the list is empty and all required counts and coefficients are zero. It is the only possibility we try when \(t<L_0\).

\paragraph{Enumeration at one call.}
For \(t\ge L_0\) guess a list of separator vertices of total \(c_v\) at most \(2\sqrt6\,t\), including all labels and slot lists. Test the bound by comparing \((\sum_v c_v)^2\) with \(24t^2\), where \(t\) is the rational radius of the call and the sum runs over the guessed list. An empty separator is allowed. Enumerate all uses of their positions. They may meet pending requirements, match one another, supply terms to the named centers, or create new pending entries to be supplied in child calls. In this last case prescribe exactly the complementary position, as above. Use the same rules as in a realization. Distribute all remaining old requirements and all new ones among at most \(6\) children of radius \(0.5774t\). Distribute the counts and coefficients as well, after subtracting the contributions of the guessed vertices. Require nonnegative residual values. Use these same choices of branches for the entire parameter space.

A branch with a failed child is discarded. In every other branch add the affine function of the chosen vertices to the sum of the child envelopes. We can do this since the quadratic coefficients assigned to the children and separator sum to the prescribed totals. Take the minimum over branches. By induction all retained choices are realizations. Each child satisfies its requirements, so the matching of positions to the separator is exact. No planar drawing or bound on the sum of squares is needed for this direction.

\paragraph{Coverage of planar realizations.}
We show by induction that the computed minimum, at every parameter value, is no greater than that of any planar realization in the call satisfying
\begin{equation}\label{eq:callmass}
                     \sum_v c_v^2+\varepsilon^2 P^2\le t^2 .
\end{equation}
At the root the required realizations satisfy this by \(P\le BS\) and \(1+\varepsilon^2B^2\le1.00001^2\). The test on \(P\) cannot reject such a call. When \(t<L_0\) there is no room for a vertex.

Fix a nonempty planar realization satisfying \eqref{eq:callmass}, and let \(p_v\) be the length of the pending entries supplied at vertex \(v\). Apply \cref{lem:weighted} to its graph of internal matches with costs \(c_v\), masses \(c_v^2+\varepsilon^2P p_v\) and mass bound \(t^2/3\). Both the total mass and the sum of squared costs are at most \(t^2\), so \eqref{eq:discretesep} with \(j=2\) bounds the separator cost by \(2\sqrt6\,t\). Group the remaining components in arbitrary order. Start a new group whenever the next component would make the mass exceed \(t^2/3\). The masses of any two consecutive groups sum to more than this limit, so there are at most \(6\) groups.

Take these groups as the children. In one group let \(P_0\) be the length of the old requirements remaining there and \(P_1'\) the length of the new ones. We have \(P_0^2\le P P_0\). The new requirements come from the separator and have total length at most \(3\cdot 2\sqrt6\,t<15t\). Hence for this child
\[
 \sqrt{\sum_{v\text{ in group}}c_v^2+\varepsilon^2(P_0+P_1')^2}
     \le t/\sqrt3+\varepsilon P_1'\le0.5774t .
\]
Here we used the triangle inequality and the old mass bound on the group. Thus \eqref{eq:callmass} holds in each child. The branch using these choices is enumerated, and the claim follows by induction and addition of costs.

\paragraph{Number of functions.}
A call has at most \(d^{4.90t}\) branches for \(t\ge L_0\). For given vertex types, weights and slot lengths, vertex choices cost at most \(d^{\sum c_v}\) by the catalogue bounds. This includes all possible terms of center slots, paid for by their lengths. The other data have \(n^{O(t/\varepsilon)}\) choices. Indeed \(P\le t/\varepsilon\), the pending positions already specify their data, and each new pending entry is determined by a separator position. There are \(O(t/\varepsilon)\) positions to distribute or match. Vertex types, lengths, indices, assignments to children, counts and quadratic coefficients all take values in sets of size \(n^{O(1)}\), since \(t\le 1.00001 S\), \(s\le2^{250}\) and \(D\le60L_0k\). The constants in these structural bounds are independent of \(C_0\). Now \(2\sqrt6<4.90\), so the choice of \(C_0\) gives the stated bound.

We claim that for \(l\ge1\) nonempty calls of radii at most \(t\) in the same \(r=2j\) parameters, the number of simultaneous strict tuples is at most
\begin{equation}\label{eq:jointcalls}
                           (l+1)^r d^{11.65rt}.
\end{equation}
As always, identify identical affine functions in each list. The claim holds for \(t<L_0\) and for \(r=0\). Induct on the number of remaining levels of the search.

Use \cref{lem:joint} to record at most \(r\) selected calls and their winning functions. The index sets have at most \((l+1)^r\) possibilities, by padding sorted lists with zeros. For each function fix one branch and one tuple of child functions realizing it, independently of the point where it wins. The choices of branches in a record cost a factor of at most \(d^{4.90rt}\).

At a point witnessing the original strict tuple, all the selected child functions must be strict minima in their own lists. Indeed, a cheaper child would give a cheaper sum in the same branch, and a different tied affine function would give a different tied sum. The other children and the separator can be held fixed because the branch fixes all their requirements. Here we can include in the comparison even the sums discarded during the search. There are finitely many possible affine sums before any pruning. Each retained strict tuple holds on an open set, so we can choose the witness off all equality hyperplanes between distinct sums in the same call. Pruning preserves the minimum value at that point.

Thus for the fixed indices and branches it suffices to count simultaneous choices of at most \(6r\) children of radii at most \(0.5774t\). Their functions determine the selected parent functions by addition, and the record determines the entire tuple. By induction the count, including indices and branches, is at most
\[
    (l+1)^r d^{4.90rt}\,(6r+1)^r d^{11.65 r\cdot0.5774t}
                  \le (l+1)^r d^{11.65rt}.
\]
The same bound covers a branch with no children. The inequality uses \(6r+1\le25\), \(d\ge2\), \(t\ge L_0\) and \(4.90+5/L_0+11.65\cdot0.5774<11.65\). This proves \eqref{eq:jointcalls}, hence \eqref{eq:piecebounds} at the initial radius.

\paragraph{Time.}
Use \cref{lem:joint} on the full parameter space to form the sums and then to retain the active functions of the union over branches. For each retained function keep one realizing branch with the corresponding child choices. By the bounds just proved the work at a call, excluding the child calls, is \(d^{O(t)}\) for \(t\ge L_0\), using fixed-dimensional arrangements. This also bounds the number of child calls. The radii decrease geometrically, so their sum along any path is \(O(S)\). Thus the entire search takes \(d^{O(S)}=n^{O(D)}\) operations. This proves the lemma.
\end{proof}

\subsection{Computing local choices without the witness}\label{sec:repconstruction}

The algorithm generates the possible blocks independently. We describe a block by the records of its pieces, their counts, and the number of named external centers. The names are local to a block. There is no need to match names between blocks.

\begin{lemma}\label[lemma]{lem:representatives}
For each \(s\) we can construct a new catalogue in \(n^{O(D)}\) operations. All its feasible diagrams admit the expansion in \cref{lem:solver}. If a witness has the partition and grouping of \cref{lem:cut,lem:merge}, the new catalogue has a witness with \(D'=RS\) and
\begin{equation}\label{eq:step}
     M'\le1.00002\left[ U+23.4S\left(6h+\frac{2U}{GS}\right)\right].
\end{equation}
The catalogue bounds and \eqref{eq:vertexbound} hold with \(D'\).
\end{lemma}
\begin{proof}
First generate the realizations of each possible piece. Then generate the records of the pieces in one block. For a block adjacent to one or two external centers, the simultaneous minima in \cref{lem:joint} determine which tuples of realizations to keep. We check expansion for every resulting diagram and preservation of one planar optimum separately.

For each record of length at most \(BS\), each pair of counts, each \(j\in\{0,1,2\}\) and each choice of quadratic coefficients, form the list in \cref{lem:piece}. We can generate the records in \(n^{O(D)}\) operations. Each entry of length \(b\) has at most \(d^b\) possibilities up to a constant for signs and kinds, and the lengths and other specifications take only \(n^{O(1)}\) values per position.

\paragraph{One block.}
Choose a nonempty sequence of piece records with \(r_P\le BS\), \(u_A=\sum_{P\in A}u_P\le(B+G+1)S\). Put \(l=|A|\), \(r_A=\sum_{P\in A}r_P\). Require a single piece if \(j=0\). Choose the specifications for each piece, with a common list of \(j\) names. Match any subset of the matching entries of the records in opposite pairs inside the block. The others are matching entries of the new label. Keep all bounded center entries of the records. The counts of the new label are the sums of the corresponding piece counts. Skip any choice with an empty list.

For \(j=0\) take a cheapest realization. If \(r_A=0\) as well, put this choice on the separate list of closed choices.

For \(1\le j\le2\), compare the piece realizations as functions of the \(2j\) coordinates of the named centers, again omitting the common quadratic parts. Apply \cref{lem:joint} to the \(l\) piece envelopes. By \eqref{eq:piecebounds}, at most
\begin{equation}\label{eq:productcatalogue}
          (1+l)^{2j}d^{11.65\cdot2j\cdot1.00001 S}
                      \le (1+l)^{2j}d^{23.4jS}
\end{equation}
tuples suffice. For each retained tuple take the sum of the constant costs. At each used name add the quadratic terms assigned to that name to form a single free center entry. Omit tuples with an aggregate coefficient above \(n\). In the replacement of a witness the totals were fixed by the specifications, so this omission does not affect it. The new entry has length equal to the new label weight.

\paragraph{Weights and catalogue sizes.}
The logarithm in base \(d\) of the number of choices has two main contributions, the records of length \(r_A\) and the realizations for those records. Denote the bound on the second contribution by \(v\). We allow the additional factor \(1+\sigma\), with \(\sigma=10^{-6}\), for the remaining data. For each new label other than a closed choice put
\begin{equation}\label{eq:catweight}
 w'_A=\left\lceil(1+\sigma)(r_A+v)\right\rceil,\qquad
 v=\begin{cases}
     0&j=0,\\
     23.4jS&1\le j\le2 .
   \end{cases}
\end{equation}
We have \(r_A+v\ge L_0\). At most two free entries are created. The sum of the lengths contributing to \(f\) is at most \(r_A\), and that contributing to \(g\) is at most \(2w'_A\). Also
\[
               w'_A\le1.00002(B+G+1+46.8)S\le RS ,
\]
using \(r_A\le(B+G+1)S\).

We bound the number of labels over all descriptions of a given weight. Record symbols contribute at most \(d^{r_A}\) times a constant per entry. The realization choices contribute at most \(d^v n^{O(1)}\) by \eqref{eq:productcatalogue} and \(l\le(B+G+1)S/\eta\) for \(j>0\). For \(j=0\) there is only one chosen realization. The remaining data, including lengths, specifications, internal matches, counts, the number of pieces and the factors for entry kinds, contribute \(n^{O(r_A+v)}\). Indeed for \(1\le j\le2\) there are \(O(S)\) pieces, and otherwise there is only one. The constants in these estimates are independent of \(C_0\). Thus for a given weight \(w\), summing over all possible totals \(r_A,v\) gives at most
\[
                  d^{w/(1+\sigma)} n^{O(w)}
                        \ \le\ d^{(1-\delta)w}
\]
labels for \(C_0\) sufficiently large. In this count we use one envelope for each full set of piece specifications. The internal choices of the separator search are already accounted for in \eqref{eq:piecebounds}.

Every center entry is either initial or an aggregate. Old entries used without aggregation retain their length. At the present step an aggregate of length \(b\) is first formed at a label of weight \(b\), with at most two such aggregates per label. Thus the number of possible center entries of length \(b\) over a branch is at most \(n^{O(1)}d^{(1-\delta/2)b}\), including the initial ones. Every matching symbol is initial or is one such center entry with a sign and level index. Including all marks, signs and indices still gives at most \(d^b\) possibilities by enlarging \(C_0\). The bound is uniform over the levels in \cref{lem:solver}. Every entry either keeps its old length or is formed at a length at most \(D'\).

Index labels by weight and center terms by entry length once per catalogue, including the initial one. A call with a small weight bound can then read just the relevant lists. The local enumerations, including descriptions giving closed choices, and \cref{lem:joint} take \(n^{O(D)}\) time.

\paragraph{Expansion.}
Keep a realizing tuple with each label. In a new diagram expand all tuples, restoring internal centers and all pairings inside pieces and blocks. Each matched pair with the current level index joins its old center entry to the internal center using its copy, with identical cost. The old matching entries reaching outside the block are paired as in the new diagram. Send all summands of an aggregate to the center receiving that aggregate, and restore each bounded entry of a record to its old mark at the same center. Thus the sum of the quadratic terms at every surviving center is unchanged. This argument uses equality of polynomials even when different input sets gave those polynomials. Expanding back to the initial catalogue gives actual disjoint input sets there by \cref{lem:initial}. The costs of the internal centers are the exact minima already included in the labels. This gives an old diagram with the same totals and cost. The procedure works also for closed choices and for repeated occurrences of a label.

\paragraph{Preserving a planar optimum.}
For the partition of the witness, use its records, counts, internal matches and coefficient choices, with distinct local names for distinct neighbors in \(H\). Keep the actual center positions fixed in \(H\) and at boundary factors. For each block the new labels include a tuple of no greater cost at these positions. The terms at the boundary factors remain unchanged. At the centers in \(H\) the terms may change, but they still come from the same blocks. Reoptimizing the centers cannot increase the cost. Expansion and \cref{lem:initial} imply equality with the optimum.

Each boundary factor still has weighted degree at most \(RS\). The new graph is planar by \cref{lem:merge}. A piece may now contribute to a name previously used only by another piece of its block. The block as a whole already had that adjacency, since its names were exactly its neighbors in \(H\). Parallel entries can follow the same adjacency. A missing adjacency can simply be deleted. In particular, if a name is unused it requires no edge. An isolated center can be omitted from the witness, which only decreases the center count. Internal matches in a block do not require edges after contraction. We keep the old closed choices as well.

Count closed choices with weight zero. By \(r_A+v\ge L_0\), \eqref{eq:catweight} gives \(w'_A\le1.00002(u_A+v)\) for every other label. Sum over the blocks of the witness. By \cref{lem:merge} the contribution of \(v\) for \(1\le j\le2\) is at most \(23.4S(6h+2U/(GS))\). This proves \eqref{eq:step}.
\end{proof}

\subsection{Choosing a scale}\label{sec:recursion}

\begin{proof}[Proof of \cref{lem:solver}]
Construct the catalogue of \cref{lem:representatives} at each scale of \eqref{eq:scales}. For the analysis we may choose the partition \(T_0,T_1,H\) of the witness separately at each scale. We show that some scale satisfies \eqref{eq:potential}. Set \(a=3.68\), \(b=166\), \(c=1.06\). Equations \eqref{eq:wgt} and \eqref{eq:step} give
\begin{equation}\label{eq:boundM}
       M'\le a\frac{6DM+Q}{S}+cP_1+b hS+10^{-6}M .
\end{equation}
Indeed \(1.00002(1+46.8/G)(1+3.47/(B/2-6.94))<c\),
\(2\sqrt3\,c<a\), and \(24c+1.00002\cdot140.4<b\). The term from \(4\eta M\) is smaller than \(10^{-6}M\).

For each free center \(u\) put \(y_u=d_u/D\). Per unit of degree, the three treatments \(T_0,T_1,H\) contribute respectively the three terms in
\[
       F_s(y)=\min\{a(y+16)/s,\,c,\,bs/y\}.
\]
Use the first treatment for \(y+16\le cs/a\), the last for \(y>bs/c\), and the middle one otherwise. This realizes the minimum and satisfies the degree restrictions since \(c/a<1<b/c<R\).

For every \(y>0\) we have \(\sum_s F_s(y)<12.8\). Up to \(y=64b/c\) all the terms are nondecreasing, so we may assume \(y\ge64b/c\). Set \(x=a(y+16)/(64c)\). Since \(a(b+16c/64)/c^2<550\), extending the sum in both directions gives
\[
  \sum_s F_s(y)\le c\sum_{i\in\Zbbb}\min\{x/2^i,1,550\cdot2^i/x\}.
\]
The latter expression is invariant under doubling \(x\) and under replacing \(x\) by \(550/x\). Between successive breakpoints it is a sum of nonnegative multiples of \(x,1,1/x\), hence convex. The breakpoints are \(2^i\) and \(550\cdot2^i\), so by the two symmetries it suffices to evaluate at \(x=1\). At \(x=1\) the ten terms \(i=-9,\ldots,0\) in the series are one. The two geometric tails sum to \(1+550/512\), and \(c(11+550/512)<12.8\).

On the other hand
\[
 \sum_s\left((Rs)^{-1/28}-6a/s-10^{-6}\right)
  >0.658\sum_{i=0}^{239}0.9755^i-12a/64-240\cdot10^{-6}>26 .
\]
The first inequality uses \((64R)^{-1/28}>0.658\) and \(2^{-1/28}>0.9755\), verified by taking 28th powers. The second is a rational comparison. The free centers have total weighted degree at most \(2M\). Thus \(\sum_s\sum_u d_u F_s(y_u)\le25.6M\), summing only over free centers. Thus at some scale \eqref{eq:boundM} gives \(M'\le M(Rs)^{-1/28}\), as required. The algorithm tries all scales without knowing the degrees.
\end{proof}
\section{Planar connections with two or three terminals}\label{sec:wire}

The reduction must carry many independent choices through a planar graph. A separate path for each choice would make a crossing of two bundles expensive. Instead we represent a bundle of \(t\) choices by a single integer with \(t\) digits. We construct a planar graph that supplies the same integer at two or three terminals. Its size \(O(t^{p_*})\) determines the exponent in \cref{thm:lower}.

\subsection{The connection lemma}\label{sec:connection}

Here and in \cref{sec:routing} we use a finite optimization problem suggested by the identity
\[
        \min_{z\in\Rbbb^2}\big(a\|z\|^2-2v\cdot z\big)
               =-\|v\|^2/a \qquad(a>0).
\]
When several choices supply vectors to one center, we must add the vectors before taking the square. The resulting products let us compare choices made at different edges.

Call the vertices of a loopless multigraph \emph{hubs}. Each edge \(e\) of the graph has a finite nonempty label set. A label \(x_e\) gives a rational cost \(c_e(x_e)\) and a vector \(u_{ej}(x_e)\in\Qbbb^2\) at each endpoint \(j\). Each hub \(j\) has two positive rationals \(a_j,\tau_j\). Write
\[
 \langle v,w\rangle_\tau=v_1w_1+\tau v_2 w_2,\qquad
 \|v\|_\tau^2=\langle v,v\rangle_\tau .
\]
The \emph{energy} of the labeling \(x=(x_e)_e\) is
\begin{equation}\label{eq:energy}
      \energy(x)=\sum_e c_e(x_e)
          -\sum_j\frac1{a_j}\left\|\sum_{e\ni j} u_{ej}(x_e)\right\|_{\tau_j}^2.
\end{equation}
For \(\tau_j=1\), the negative term is the minimum above with \(a=a_j\) and \(v=\sum_{e\ni j}u_{ej}(x_e)\). Allowing a rational factor \(\tau_j\) keeps the tables rational. In the geometric construction of \cref{sec:layout}, multiplying the second coordinate of each incident vector at \(j\) by \(\sqrt{\tau_j}\) gives the usual Euclidean squared norm.

A \emph{connection} is embedded in a closed disk whose boundary meets the graph only at its terminals. Its internal cost counts all scalar costs and the negative squares of internal hubs only. At a terminal it supplies the sum of its incident vectors. We defer the negative square there until all connections sharing the terminal have supplied their vectors. A \emph{strip} has two terminals and a \emph{triangle} has three.

For integers \(t\ge1\), \(d\ge2\) and integer radix \(b\ge10^{9+t}d\) define the words
\[
 \Wbbb_{t,d}=\left\{\sum_{i=0}^{t-1} b^i x_i : x_i\in\{0,\ldots,d-1\}\right\}.
\]
The radix remains fixed within a construction. For terminal values \(X=(X_j)_{j\in J}\) put
\begin{equation}\label{eq:wire1}
 \Phi_{t,d}(X)=
 \mathbf{1}_{\{X\ \text{is not constant with value in }\Wbbb_{t,d}\}}
    +\min_{w\in\Wbbb_{t,d}}\sum_{j\in J}|X_j-w|.
\end{equation}

The two terms in \(\Phi_{t,d}\) serve different purposes. The indicator gives a unit penalty even for a very small error. The distance term bounds the change in cost when we replace all outputs by one legal word. This matters because intermediate outputs can be fractional or negative.

\begin{lemma}\label[lemma]{lem:wire}
Let \(t,d,b\) be as above and \(J\) have two or three elements. Prescribe rational vectors \(\omega_j\in\Qbbb^2\), positive rational charges \(\lambda_j\) for \(j\in J\), and a rational \(0<g\le\max_j\lambda_j\). There is a planar connection with the following properties.
\begin{enumerate}
\item Every labeling determines rational outputs \(X_j\) with \(|X_j|\le10^t d b^{t-1}\), contributes \(\omega_j X_j\) at \(j\), and has internal cost at least
\begin{equation}\label{eq:wire2}
                \sum_{j\in J}\lambda_j X_j^2+g\Phi_{t,d}(X).
\end{equation}
\item Each \(w\in\Wbbb_{t,d}\) has a labeling with all \(X_j=w\) and cost exactly \(\sum_j\lambda_j w^2\).
\item The number of internal hubs and edges is \(O(t^{p_*})\), with \(p_*\) defined in \cref{sec:wire-size}. Each edge has at most \(t^{O(1)}d^2\) labels. If the prescribed entries have at most \(b_0\) bits, all coefficients have \(t^{O(1)}(b_0+\log b)\) bits. Construction time is polynomial in \(t,d,b_0,\log b\).
\item Put \(S=\sum_j\lambda_j\) and \(A=\max\{1,S,1/S,\max_j\|\omega_j\|\}\). The absolute values of all entries in the edge tables and of all internal hub parameters and their reciprocals are at most \(A^2 b^{O(t)}\).
\end{enumerate}
\end{lemma}

\paragraph{Why three terminals?}
In a strip both ends must recover two low blocks \(x,y\) of equal length. We also need a new hub \(h\) to receive both blocks. Thus each block has three destinations, which requires a triangle. If we tried to send both blocks to \emph{three} terminals and \(h\) in the next step, each block would need four destinations. Instead we send \(x,y,x+y\) to \(h\) and to three different pairs of terminals. Each terminal can recover both blocks from the two values it receives. This keeps the number of terminals at most three at every depth.

The rest of this section proves \cref{lem:wire}. We first place the child connections and derive the charges at their contacts. We then verify the cost bound for all labelings. The choice of block lengths enters only in bounding the size and the parameters of the construction.

\subsection{Placement and the words carried by the children}\label{sec:children}

Write \(r=|J|\) and \(S=\sum_j\lambda_j\). We use induction on \(t\). If \(t\le2\), join the terminals to a central hub with \(a=\tau=1\). Independently on each edge choose a word \(X_j\in\Wbbb_{t,d}\), contributing \(\omega_j X_j\) at its terminal, \((R_0 X_j,0)\) at the central hub and cost \((\lambda_j+r R_0^2)X_j^2\). With \(R_0=1+g(1+r b^t)\), the excess over the prescribed diagonal costs is
\[
                 R_0^2\sum_{j<j'}(X_j-X_{j'})^2.
\]
If the words disagree this is at least \(g(1+r b^t)\), which suffices by comparison with the word zero in \eqref{eq:wire1}. A common word gives equality.

Suppose \(t\ge3\). Choose an integer \(l\ge1\) with \(m=t-2l\ge1\) as specified in \cref{sec:wire-size}. Write
\[
        L=b^l,\qquad W=L^2,\qquad
        w=x+Ly+Wz,
\]
where \(x,y\in\Wbbb_{l,d}\) and \(z\in\Wbbb_{m,d}\). Name the terminals \(u,o\) or \(u,v,o\), with \(\lambda_o\) largest. Introduce one hub \(h\) with denominator \(S\). \Cref{tab:contacts} specifies the child disks by their contacts. Each word in the table is the value required in the equality labeling.
\begin{table}[htbp]
\centering
\begin{tabular}{lcccc}
\toprule
Parent & \(x\) & \(y\) & \(x+y\) & \(z\)\\
\midrule
Strip & \(uoh\) & \(uoh\) &  & \(uo,oh\)\\
Triangle & \(uvh\) & \(voh\) & \(uoh\) & \(uo,vo,oh\)\\
\bottomrule
\end{tabular}
\caption{Contacts of the children. Each group of letters gives the contacts of one child. The first three word columns give triangles of length \(l\), and the last gives strips of length \(m\).}\label{tab:contacts}
\end{table}

Call the \(r\) triangles carrying the low blocks the \emph{low children} and the \(r\) strips carrying \(z\) the \emph{high children}. The child carrying \(x+y\) uses alphabet size \(2d-1\). No digit produces a carry, and \(b\ge 10^{9+l}(2d-1)\) since \(l<t\). All other children use alphabet size \(d\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=1cm,y=1cm]
\coordinate (u) at (0,0);
\coordinate (h) at (2.65,0);
\coordinate (o) at (5.3,0);
\path[gmShade] (u) .. controls (1.0,1.78) and (4.3,1.78) .. (o)
    .. controls (3.95,.60) .. (h) .. controls (1.35,.60) .. (u);
\path[gmShade] (u) .. controls (1.0,-1.78) and (4.3,-1.78) .. (o)
    .. controls (3.95,-.60) .. (h) .. controls (1.35,-.60) .. (u);
\draw[gmHl] (u) .. controls (.68,2.78) and (4.62,2.78) .. (o);
\draw[gmHl] (h)--(o);
\foreach \point in {u,h,o} \node[kmTerminal] at (\point) {$\point$};
\node[gmLabel] at (2.65,.76) {$x$};
\node[gmLabel] at (2.65,-.76) {$y$};
\node[kmNumber] at (2.65,2.085) {$z$};
\node[kmNumber] at (3.975,0) {$z$};
\node[gmPanel] at (2.65,-1.96) {(a) Strip};
\begin{scope}[shift={(7.4,-1.36)}]
\coordinate (a) at (0,0);
\coordinate (b) at (2.65,3.37);
\coordinate (c) at (5.3,0);
\coordinate (i) at (2.65,1.18);
\path[gmShade] (a)--(b)--(c)--cycle;
\draw[gmE] (a)--(i)--(b);
\draw[gmHl] (a)--(c)--(i) (c)--(b);
\foreach \point/\lab in {a/u,b/v,i/h,c/o}
  \node[kmTerminal] at (\point) {$\lab$};
\node[gmLabel] at (1.92,1.60) {$x$};
\node[gmLabel] at (3.38,1.60) {$y$};
\node[gmLabel] at (2.65,.50) {$x+y$};
\foreach \x/\y in {2.65/0,3.975/1.685,3.975/.59}
    \node[kmNumber] at (\x,\y) {$z$};
\node[gmPanel] at (2.65,-.60) {(b) Triangle};
\end{scope}
\end{tikzpicture}
\caption{Recursive placement for \(t\ge3\). The white disks denote the terminals and the new hub \(h\). In (a) two triangular children (orange) carry words \(x,y\), and two strips (red) carry the high block \(z\). In (b) a third triangular child carries \(x+y\), and all three strips carry \(z\). The labels show consistent values. Narrowing the regions and strips leaves intersections only at common contacts.}
\label{fig:wire}
\end{figure}

For the strip the two triangular disks occupy opposite sides of the path \(uho\). For the triangle the three sectors about \(h\) give the triangular disks. Reserve narrow regions for the strips along the indicated edges in \cref{fig:wire}, tapering at their ends. Shrink the triangular regions slightly away from the edges, leaving the corners fixed. This gives the required planarity in either cyclic order of the external terminals.

\subsection{A common identity for strips and triangles}\label{sec:wire-hub}

The two coordinates at \(h\) have different tasks. One forms the product of the low part \(x+Ly\) and the high part \(Wz\) in \(w^2\). The other lets us charge each low child separately, while imposing a large penalty if the terminals decode different low parts.

\paragraph{Decoding the low part.}
Let \(P\) have rows in terminal order and columns in the order of the low children in \cref{tab:contacts}. For a strip and a triangle, respectively, set
\begin{equation}\label{eq:decodeP}
\begin{array}{c@{\qquad\qquad}c}
 P=\begin{pmatrix}1&L\\1&L\end{pmatrix}
 &
 P=\begin{pmatrix}1-L&0&L\\ 1&L&0\\0&L-1&1\end{pmatrix}.
\end{array}
\end{equation}
The nonzero entries of each row specify exactly the children that reach that terminal. In a triangle, for example, \(u\) receives \(x\) and \(x+y\). It obtains \(x+Ly\) as \((1-L)x+L(x+y)\). The other two rows give the same value. Conversely, if all entries of \(Pa\) agree, then in the triangle the last two rows give \(a_3=a_1+a_2\).

For \(v\in\Rbbb^r\) write
\[
        \bar v=\frac1r\sum_j v_j,\qquad
        V(v)=\frac1r\|v\|^2-\bar v^2
             =\frac1{r^2}\sum_{j<j'}(v_j-v_{j'})^2 .
\]
We want the cost to contain a large multiple of \(V(Pa)\). A negative square at \(h\) can supply the term \(-\overline{Pa}^{\,2}\). The difficulty is that \(\|Pa\|^2\) contains products between different children, whereas a child can charge only for its own output.

\paragraph{Making the columns orthogonal.}
Append one row to \(P\), given respectively by
\[
           \gamma^{\mathsf T}=(1,-2L)
          \qquad\text{or}\qquad
           \gamma^{\mathsf T}=(L,-1,L-1).
\]
The columns of the enlarged matrix are orthogonal. In the strip the original inner product is \(2L\). In the triangle the three inner products in order \(12,13,23\) are \(L,-L(L-1),L-1\). In each case the last row cancels them. Thus, writing \(P_i\) for column \(i\) of \(P\), we have
\begin{equation}\label{eq:orthogonal}
          \|Pa\|^2+(\gamma^{\mathsf T}a)^2
                 =\sum_i(\|P_i\|^2+\gamma_i^2)a_i^2 .
\end{equation}
The right side is a sum of individual charges. The second coordinate at \(h\) will subtract the extra square on the left.

\paragraph{The parameters at \(h\).}
Recall that the denominator at \(h\) is \(S\). Use
\[
 R=10r b^t,\qquad \tau_h=\frac{1+R^2}{r},\qquad
 e_i=(-R\overline{P_i},\gamma_i),\qquad e_0=(1/R,0).
\]
For low child \(i\) use the charge
\[
 H_i=\frac Sr\left(R^2\|P_i\|^2+(1+R^2)\gamma_i^2\right)
\]
at \(h\). To see this choice, let \(a=(a_i)_i\) be the low outputs there, put \(\widehat Y=Pa\), and let \(z_h\) be the high output there. Temporarily suppose each low child gives the same output \(a_i\) at all of its contacts. By \eqref{eq:orthogonal} its charges and those of the other low children sum to
\[
 \frac Sr\sum_{j,i}P_{ji}^2a_i^2+\sum_i H_i a_i^2
 =\frac{S(1+R^2)}r\left(\|\widehat Y\|^2+(\gamma^{\mathsf T}a)^2\right).
\]
Add the charge \(SW^2z_h^2/R^2\) for the high output at \(h\). The vector at \(h\) will be \(S(\sum_i e_i a_i+We_0z_h)\), so its negative square subtracts
\[
 S\left[\left(-R\overline{\widehat Y}+Wz_h/R\right)^2+
                       \tau_h(\gamma^{\mathsf T}a)^2\right].
\]
Both the extra square and the pure \(z_h^2\) term cancel. What remains is
\begin{equation}\label{eq:variancehub}
      SR^2 V(\widehat Y)+\frac Sr\sum_j
                  \big(\widehat Y_j^2+2W\widehat Y_jz_h\big).
\end{equation}
If the low parts agree and the high outputs agree, the sum in \eqref{eq:variancehub} is unchanged when \(S/r\) is replaced inside the sum by the prescribed weights \(\lambda_j\). This is why we can use the same unweighted variance for all choices of terminal charges.

\subsection{The inputs to the children and the parent outputs}\label{sec:wire-parameters}

At each contact we specify a pair \((\omega',\lambda')\). A child output \(a'\) supplies the vector \(\omega'a'\) and contributes the charge \(\lambda'(a')^2\) in the inductive lower bound.

\paragraph{Low children.}
For child \(i\) use the pairs
\[
  (P_{ji}\omega_j,SP_{ji}^2/r)\text{ at }j\text{ with }P_{ji}\ne0,
  \qquad (Se_i,H_i)\text{ at }h .
\]
Give it penalty parameter \(g_1=100S b^{2t}\). This will exceed the possible error in all the terminal costs together. It is admissible because \(\gamma_i\) is a nonzero integer and hence \(H_i\ge SR^2/r\ge g_1\). Write \(a_{ji}\) for the actual output at \(j\), setting \(a_{ji}=0\) at missing contacts. The output at \(h\) is \(a_i\) as above.

\paragraph{High children.}
There is a strip from \(o\) to each other terminal and one from \(o\) to \(h\). At the ends different from \(o\) use
\[
          (W\omega_j,\lambda_j W^2)\text{ at }j\in J\setminus\{o\},
        \qquad (SW e_0,SW^2/R^2)\text{ at }h .
\]
Write \(z_j,z_h\) for the outputs at these ends. At \(o\) give each strip the pair \((W\omega_o/r,\lambda_o W^2/r)\). Thus \(o\) receives the average \(z_o=\bar\zeta\) of its \(r\) outputs \(\zeta_1,\ldots,\zeta_r\), multiplied by \(W\omega_o\). The charges there sum to \(\lambda_o W^2(z_o^2+V(\zeta))\). The variance will penalize disagreement among the strips. Since \(\lambda_o\ge S/r\) and \(r\le3\), the charge coefficient at \(o\) is large enough for penalty parameter \(g_2=SW^2/100\) on each strip.

\paragraph{Parent outputs.}
The actual low part at terminal \(j\) is \(Y_j=\sum_i P_{ji}a_{ji}\). It may differ from the value \(\widehat Y_j\) decoded at \(h\). The total vector at terminal \(j\) is \(\omega_j X_j\), where
\begin{equation}\label{eq:parentoutput}
                      X_j=Y_j+Wz_j .
\end{equation}
All low outputs have absolute value at most \(2\cdot 10^l d b^{l-1}\), and all high outputs at most \(10^m d b^{m-1}\). Each row of \(P\) has two nonzero entries of absolute value at most \(L\). Since \(t=2l+m\) with \(l,m\ge1\), we obtain
\[
          |X_j|\le 4\cdot10^l d b^{2l-1}+10^m d b^{t-1}
                   \le10^t d b^{t-1}.
\]
The large radix makes the low part small compared with one unit of the high part. Indeed with \(\rho=10^{-9}\) the radix condition in each child gives
\begin{equation}\label{eq:absval}
      |a_i|,|a_{ji}|\le\rho L,\qquad
      |Y_j|,|\widehat Y_j|\le2\rho W,\qquad
      |z_j|,|z_h|\le b^m .
\end{equation}

\subsection{The cost of an arbitrary labeling}\label{sec:wire-cost}

Call the internal cost of a connection minus its prescribed terminal charges its \emph{excess}. Write \(B\) for the excess of the parent and \(B_Q\) for that of a child \(Q\). We express \(B\) as the sum of the child excesses, the two variances above and one error term. A disagreement in the low part incurs a penalty large enough to cover the entire error. Once the low part agrees, only the product of the low and high parts can contribute an error.

\paragraph{The excess identity.}
To pass from \eqref{eq:variancehub} to the actual costs, correct the low charges at the external terminals from \(a_i^2\) to \(a_{ji}^2\), add the external high charges, and subtract \(\sum_j\lambda_j X_j^2\). The terms \(\lambda_j W^2z_j^2\) cancel. At \(o\) the extra variance remains. This gives
\begin{equation}\label{eq:combined}
\begin{aligned}
 B&=\sum_Q B_Q+SR^2 V(\widehat Y)+\lambda_o W^2 V(\zeta)+E,\\
 E&=\frac Sr\sum_{j,i}P_{ji}^2(a_{ji}^2-a_i^2)
      +\frac Sr\sum_j\big(\widehat Y_j^2+2W\widehat Y_j z_h\big)
      -\sum_j\lambda_j\big(Y_j^2+2W Y_j z_j\big).
\end{aligned}
\end{equation}

For a word \(w=x+Ly+Wz\), choose equality labelings for the words in \cref{tab:contacts}. All \(B_Q\) vanish, \(Y_j=\widehat Y_j=x+Ly\) for every \(j\), and all high outputs equal \(z\). The variances are zero, and \(E=0\) since \(\sum_j\lambda_j=S\). This gives the required cost and outputs for every word.

\begin{claim}\label[claim]{cl:pays}
Every labeling satisfies \(B\ge g\Phi_{t,d}(X)\).
\end{claim}
\begin{proof}
We treat low and high errors separately. For a low error the variance or one failed child suffices to cover the entire possible loss. For a high error we must take account of how far apart the words are. We start with the coarse bounds
\begin{equation}\label{eq:coarse}
          |E|\le 8S b^{2t},\qquad g\Phi_{t,d}(X)\le 4S b^{2t}.
\end{equation}
The first sum defining \(E\) has absolute value at most \(2SL^4\). Each row has two nonzero entries and the difference of the two nonnegative squares has magnitude at most \(L^2\). Each of the other sums has absolute value at most \(3S b^{2t}\) by \eqref{eq:absval} and \(Wb^m=b^t\). For the second bound, compare every \(X_j\) to the legal word zero and use \(|X_j|\le b^t\), \(r\le3\) and \(g\le S\).

\paragraph{A failure in the low part.}
If some low child fails to give one common legal word, its indicator in \eqref{eq:wire1} equals one. Its excess alone is at least \(g_1=100S b^{2t}\). Otherwise the low children each give a common legal word, so \(Y=\widehat Y\) has integer entries. If two entries differ, \(V(\widehat Y)\ge 1/r^2\), and \(SR^2 V(\widehat Y)\ge100S b^{2t}\). In either event \eqref{eq:coarse} proves the claim, as every child excess and both variances are nonnegative.

\paragraph{A common low part.}
We are left with \(Y_j=\widehat Y_j=u_0=x+Ly\) for all \(j\), where \(x=a_1,y=a_2\) are legal words. This follows from the second row of \(P\). In a triangle the third low word is then \(x+y\). We have \(|u_0|\le 2\rho W\). The error reduces to
\[
                   E=2W u_0\sum_j\lambda_j(z_h-z_j).
\]
For each high child \(i\) choose a minimizing word \(q_i\) in \eqref{eq:wire1}, indexing the children by their occurrences at \(o\). Let \(\Phi_{\rm hi}\) be the sum of their penalties \(\Phi_{m,d}\) before multiplication by \(g_2\), and let \(\Delta=\max_i q_i-\min_i q_i\). Every \(z_j\), including the average at \(o\), and \(z_h\) are within \(\Phi_{\rm hi}+\Delta\) of \(q_1\). Thus
\[
       |E|\le 8\rho S W^2(\Phi_{\rm hi}+\Delta),\qquad
       \Phi_{t,d}(X)\le 4W(\Phi_{\rm hi}+\Delta).
\]
For the second estimate use the legal word \(u_0+Wq_1\). If \(\Phi_{\rm hi}+\Delta=0\) all outputs equal this word. Otherwise either an indicator equals one or two integer words differ, so \(\Phi_{\rm hi}+\Delta\ge1\), which also covers the parent indicator.

It remains to bound the spread \(\Delta\) by the high child penalties and the variance at \(o\). If \(\Delta>0\), take \(i,i'\) attaining its extremes. Then
\[
     \Delta\le\Phi_{\rm hi}+|\zeta_i-\zeta_{i'}|.
\]
Use \(2|s|\le1+s^2\) and \(1\le\Delta\) to get
\[
 \Delta\le 2\Phi_{\rm hi}+(\zeta_i-\zeta_{i'})^2
          \le 2\Phi_{\rm hi}+2r V(\zeta).
\]
The final bound also holds when \(\Delta=0\). As \(\lambda_o\ge S/r\) and \(r\le3\), we obtain
\[
 g_2\Phi_{\rm hi}+\lambda_o W^2 V(\zeta)
       \ge \frac{SW^2}{300}(\Phi_{\rm hi}+\Delta).
\]
This is at least \(|E|+g\Phi_{t,d}(X)\), since \(g\le S\) and \(8\rho+4/W<1/300\). The claim follows from \eqref{eq:combined} and induction on the high children.
\end{proof}

\subsection{Size of the construction}\label{sec:wire-size}

Use the same split \(t=2l+m\) for both kinds of parent at each length \(t\). Let \(f_1(t)\) and \(f_2(t)\) count edges plus internal hubs for a strip and a triangle, respectively. At \(t=1,2\) the two stars give \(f_1(t)=3\) and \(f_2(t)=4\). For \(t\ge3\), count the hub \(h\) once and add the sizes of the children in \cref{tab:contacts}. This gives
\[
 f_1(t)=1+2\big(f_2(l)+f_1(m)\big),\qquad
 f_2(t)=1+3\big(f_2(l)+f_1(m)\big).
\]
The alphabet size does not affect these counts. Eliminating the common sum \(f_2(l)+f_1(m)\) gives \(2f_2(t)=3f_1(t)-1\), which holds at the leaves as well. Substituting for \(f_2(l)\) cancels the cost of the new hub. We are left with a single recurrence for \(f=f_1\),
\begin{equation}\label{eq:newrec}
        f(t)=3f(l)+2f(m),\qquad 2l+m=t,\qquad f(1)=f(2)=3 .
\end{equation}

\paragraph{The exponent.}
For a bound proportional to \(t^p\) we want the contributions of the children in \eqref{eq:newrec} to sum to at most \(t^p\) with the same constant. Ignoring rounding for the moment, put \(l=\sigma t\) and \(m=\kappa t\). Differentiation gives, for \(p>1\),
\[
  \min_{\substack{2\sigma+\kappa=1\\ \sigma,\kappa\ge0}}
            (3\sigma^p+2\kappa^p)
     =\left(2(2/3)^{1/(p-1)}+2^{-1/(p-1)}\right)^{1-p}.
\]
The minimum equals one precisely when \(p=p_*\) in \eqref{eq:wire14}. The left side of \eqref{eq:wire14} increases strictly from zero as \(p_*\) increases from one and exceeds one at \(3/2\). Thus there is a unique root in this interval. From now on put \(p=p_*\). The minimizing proportions are
\[
    \sigma=(2/3)^{1/(p-1)},\qquad \kappa=2^{-1/(p-1)}.
\]
In particular \(1/6<\kappa<\sigma<1/2\), using \(1.43<p_*<1.44\) as certified below.

\paragraph{Choosing integer lengths.}
Choose \(l\) minimizing \(3f(l)+2f(t-2l)\) over positive integer lengths \(l,m\) with \(2l+m=t\). For \(t\ge30\) restrict both \(l\) and \(m\) to \([t/6,t/2]\), so that lengths at least halve along a path. Taking \(l\) nearest to \(t/3\) is admissible in this range. Dynamic programming in order of increasing length makes these choices without computing \(p_*\).

We use the shift by two in the bound \(f(t)\le C(t-2)^p\) for \(t\ge3\) to absorb integer rounding. For large \(t\), the integer \(l\) nearest to \(\sigma t\) is admissible and both \(l,m\) are at least three. The errors in the lengths are at most \(1/2\) and \(1\), respectively, so
\[
          l-2\le\sigma(t-2),\qquad m-2\le\kappa(t-2).
\]
By minimality, the induction hypothesis for this candidate split gives
\[
       f(t)\le 3C(l-2)^p+2C(m-2)^p
             \le C(t-2)^p(3\sigma^p+2\kappa^p)=C(t-2)^p .
\]
Choose \(C\) to cover the finitely many smaller lengths. The relation between \(f_1\) and \(f_2\) gives the same order bound for triangles.

\paragraph{A lower bound for these splits.}
Give a strip weight one and a triangle weight \(3/2\). The sum of weight times length to the power \(p_*\) cannot decrease under a split, by the minimum just computed. Every leaf has length at most two, so every choice of these splits uses \(\Omega(t^{p_*})\) leaves.

\paragraph{Certifying the numerical value.}
The root and its reciprocal satisfy
\[
\begin{aligned}
 1.43884978270390445 &< p_* < 1.43884978270390446,\\
 0.6949995837096958 &< 1/p_* < 0.6949995837096960 .
\end{aligned}
\]
For a rational certificate of the first interval use \(\log_e u\) evaluated by the first 80 terms of \(2\sum_{j\ge0} y^{2j+1}/(2j+1)\), where \(y=(u-1)/(u+1)\), with error at most \(2|y|^{161}/(161(1-y^2))\). For \(\exp v\) use its Taylor polynomial of degree 80 with error at most \(3^5\cdot5^{81}/81!\) for \(|v|\le5\). Let \(F(p)\) be the left side of \eqref{eq:wire14} minus one with \(p_*\) replaced by \(p\). Writing \(p_-,p_+\) for the two rational endpoints in the first displayed interval, the two expansions with these error bounds give
\[
         -1.39<10^{17} F(p_-)<-1.38,\qquad
          1.03<10^{17} F(p_+)<1.04 .
\]
Here one uses \(u=2,3/2\) in the logarithms and the two corresponding values of \(v=-\log_e(u)/(p-1)\) in the exponential. The second interval follows by taking reciprocals. In particular the reciprocal is strictly below \(0.695\).

\paragraph{Magnitudes.}
At a nonleaf of length \(t\) we have \(R=10r b^t\le30b^t\). The entries of \(P\), the vectors \(e_i,e_0\), the ratios \(H_i/S\), and both \(\tau_h\) and \(1/\tau_h\) are bounded in absolute value by \(b^{O(t)}\). The new hub has denominator \(S\). The sum \(S'\) of the prescribed charges at any one child satisfies
\[
                     S\le S'\le S b^{O(t)}.
\]
For the lower bound, a low child has a charge of at least \(g_1\) at \(h\), and a high child has a charge of at least \(SW^2/r^2\) at \(o\). The upper bound follows directly from the prescriptions. Thus the quantity \(A\) in the statement increases by a factor of at most \(b^{O(t)}\) from parent to child. The sum of the lengths on each path to a leaf is \(O(t)\) in terms of the initial length, since lengths at least \(30\) decrease by a factor of at least two. At a leaf the explicit tables involve at most the square of the incoming bound on \(A\), times \(b^{O(1)}\), since \(g\le S\) there. This proves the claimed bound on magnitudes.

\paragraph{Bit complexity.}
The depth is \(O(\log(2t))\). The alphabet size increases by a factor of at most two at each step, so the alphabet at a leaf has size \(t^{O(1)}d\) and the table there has at most its square in entries. From parameters of bit length \(b'\), each child parameter has at most \(c_0(b'+t\log b+1)\) bits for an absolute constant \(c_0\). The prescriptions use a bounded number of sums, products, divisions and radix powers. This proves the bit bound by iteration. The dynamic program and table construction take polynomial time.

\begin{proof}[Proof of \cref{lem:wire}]
The placement in \cref{sec:children} gives the required embedding. Equation~\eqref{eq:parentoutput} and \cref{cl:pays} give the outputs and cost bound for every labeling. The equality labelings following \eqref{eq:combined} realize all words. The size, magnitude and bit bounds above complete the induction.
\end{proof}
\section{Routing binary constraints in the plane}\label{sec:routing}

A variable may participate in several constraints. Our planar graph will have one group of positions for each variable along the top and one pair of positions for each constraint along the bottom. Between the two rows we must permute the positions. If we drew a separate path for each occurrence and treated every crossing separately, there could be quadratically many crossings. We use \cref{lem:wire} to interchange entire blocks of digits at a single hub.

The input to this construction is the type of instance produced in \cref{lem:grouping}. A binary constraint satisfaction problem (CSP) has a finite set of variables with finite domains. A constraint on two variables lists their allowed ordered pairs of values. An assignment satisfies the instance when it meets every constraint. We count degree by occurrences in constraints, counting a repeated variable twice in one constraint. Domains and relations are given explicitly, with domain elements indexed by integers.

\begin{lemma}\label[lemma]{lem:routing}
Let \(p=p_*\) and let \(d\ge2\) and \(q\ge1\) be integers. Given a binary constraint satisfaction instance on \(q\) variables, each of degree at most three and with domain contained in \(\{0,\ldots,d-1\}\), one can construct a planar loopless multigraph with \(O(q^p)\) vertices and edges. The minimum of its energy is zero if the instance is satisfiable and at least one otherwise. Each edge has at most \(q^{O(1)}d^2\) labels. The construction takes polynomial time in \(q,d\), and every coefficient has bit length \(q^{O(1)}\log(2d)\). The absolute values of all entries, hub parameters and reciprocals of hub parameters are at most \(2^{O(q(q+\log(2d)))}\).
\end{lemma}

\subsection{The model and the use of strips}\label{sec:interface}

We construct the graph of \cref{lem:routing} in three steps. We first give local tests for splitting and crossing words. We use these to perform the required permutation, then impose the variable and constraint conditions at its two ends. The objective is the energy in \eqref{eq:energy}. Each edge, including each of several parallel edges, chooses its label independently. At every vertex \(v\) outside the interiors of the strips we use \(a_v=\tau_v=1\).

We call a strip of \cref{lem:wire} a \emph{wire}. To join wires of different lengths we need a common radix. Represent a sequence \(x_0,\ldots,x_{t-1}\) by \({\bar x}=\sum_i {\bar b}^i x_i\) in base \({\bar b}=10^{9+3q}d+1\). All wires use this same radix, denoted by \(b\) in \cref{sec:wire}. We use only words of length \(t\le 3q\), so \(\bar b\ge10^{9+t}d\). A wire of length \(t\) has two terminals with rational values \(\bar x,\bar y\) satisfying \(|\bar x|,|\bar y|\le10^t d\bar b^{t-1}\). For any prescribed integer vectors \(u,v\) and positive integer coefficients \(\lambda,\mu\), the vector contributions are \(u{\bar x},v{\bar y}\), and the internal cost is
\[
 \lambda {\bar x}^2+\mu {\bar y}^2+{\pen},\qquad {\pen}\ge\Phi_{t,d}(({\bar x},{\bar y})).
\]
Indeed, \(g=1\) satisfies the hypothesis of \cref{lem:wire}. Thus \({\pen}\ge1\) unless \({\bar x}={\bar y}\) is a legal word. Every legal word has a realization with equal outputs and \({\pen}=0\). The wire uses \(O(t^p)\) vertices and edges.

For a single digit use one edge of domain size \(d\), with outputs \(ux,vx\) and unary cost \((\lambda+\mu)x^2\).

\subsection{Junctions, crossings and digit contacts}\label{sec:junctions}

At a vertex outside the wire interiors, define its \emph{local total} as the sum of the positive endpoint charges from all incident wires and single-digit edges plus the vertex's negative square. We arrange for this local total to be a nonnegative square or sum of squares, for all real inputs, including negative and fractional wire outputs. Once all wires are consistent these squares are integers. A failed test will therefore cost at least one.

\paragraph{Junctions.} To split a word into two subwords we need to square a sum of three terms. Choose vectors whose pairwise inner products are \(-1\), so that subtracting their squared sum gives the desired mixed terms. For example, take
\[
 u_1=(1,0),\quad u_2=(-1,1),\quad u_3=(-1,-2).
\]
The coefficient for each input is one plus the squared norm of its vector. This gives
\[
 2a^2+3b^2+6c^2-\|u_1 a+u_2 b+u_3 c\|^2=(a+b+c)^2 .
\]
Use \(a={\bar x},b=-{\bar y},c=-{\bar b}^j {\bar z}\) for a word \({\bar x}\) of length \(t\) and its two consecutive subwords \({\bar y},{\bar z}\) of lengths \(j,t-j\). The three endpoint coefficients are \(2,3,6{\bar b}^{2j}\), with vectors \(u_1,-u_2,-{\bar b}^j u_3\) multiplying the respective words. For legal words, the local total is zero exactly when \({\bar x}\) is the concatenation of \({\bar y}\) and \({\bar z}\), by uniqueness of base-\({\bar b}\) digits. The junction works in both directions.

\paragraph{Crossings.} To check two independent equalities at one hub, put the two pairs of words on perpendicular axes. Use one vertex with four wires in cyclic order carrying words \({\bar a},{\bar c},{\bar a}',{\bar c}'\), with equal lengths on opposite arms. Give all four endpoints coefficient 2, and use the first coordinate direction on the two \({\bar a}\) arms, the second on the two \({\bar c}\) arms. The local total is
\[
  2({\bar a}^2+{\bar a}'^2+{\bar c}^2+{\bar c}'^2)-({\bar a}+{\bar a}')^2-({\bar c}+{\bar c}')^2
       =({\bar a}-{\bar a}')^2+({\bar c}-{\bar c}')^2 .
\]
Each arm of length \(t\) expands into its individual digits by a balanced binary tree of the three-way junctions, splitting at \(j=\lfloor t/2\rfloor\) when \(t>1\). Leaves reach individual degree-two vertices with an available scalar contact. At a degree-two vertex the two scalar inputs \(x,y\) have coefficient 2 and output vectors \((x,0),(y,0)\), so the local total is \((x-y)^2\). Connect two such contacts by a single-digit edge with the prescribed coefficient at each endpoint. In particular all elementary choices are labels on edges.

Call the crossing with its four trees a \emph{swap box} (\cref{fig:swap}). To embed it in the plane, draw the four trees in disjoint sectors about the central vertex. A tree can be reflected to expose its leaves on the sector boundary in either reading direction. Place the leaves for a swap of two adjacent blocks in the order \({\bar a},{\bar c}\) on the input side and \({\bar c}',{\bar a}'\) on the output side, reading both rows from left to right. The cyclic order of the four blocks is the required alternating order. Choose the order within each block so that corresponding physical digits on its two endpoints have the same significance. Replacing each tree edge by its strip preserves the embedding, with separate angular intervals for the incident strips. Thus the zero-energy condition interchanges the two blocks without reversing either.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=1cm,y=1cm]
\foreach \u/\v/\name/\sty in {-1/1/{\bar a}/gmHl,1/1/{\bar c}/gmE,-1/-1/{\bar c'}/gmE,1/-1/{\bar a'}/gmHl}{
  \begin{scope}[xscale=\u,yscale=\v]
    \draw[\sty] (0,0)--(1.48,.82)--(.87,1.43) (1.48,.82)--(2.09,1.43);
    \foreach \x in {.87,2.09}{
       \draw[\sty] (\x,1.43)--(\x-.275,1.99) (\x,1.43)--(\x+.275,1.99);
       \node[pwpole] at (\x,1.43) {};
       \foreach \k in {-.275,.275} \node[kmBlack] at (\x+\k,1.99) {};
    }
    \node[pwpole] at (1.48,.82) {};
    \node at (1.48,2.36) {\(\name\)};
  \end{scope}
}
\node[kmTerminal] at (0,0) {\(+\)};
\node[gmPanel] at (0,-2.95) {(a) Exchanging two blocks};
\begin{scope}[shift={(7.10,0)}]
 \draw[kmGuide] (-3.14,2.47) rectangle (-.06,1.53) (.06,2.47) rectangle (3.14,1.53);
 \node at (-1.60,2.02) {Partition left half};
 \node at (1.60,2.02) {Partition right half};
 \foreach \x/\n in {-2.39/L_0,-.78/L_1,.78/R_0,2.39/R_1}
    \node at (\x,1.20) {\(\n\)};
 \draw[gmShade] (-1.52,-.56) rectangle (1.52,.83);
 \draw[gmE] (-2.39,.88)--(-2.39,-.64) (2.39,.88)--(2.39,-.64);
 \draw[gmHl] (-.78,.83)--(.78,-.56);
 \draw[gmE] (.78,.83)--(-.78,-.56);
 \node[kmWhite] at (0,.135) {};
 \foreach \x/\n in {-2.39/L_0,-.78/R_0,.78/L_1,2.39/R_1}
    \node at (\x,-.98) {\(\n\)};
 \draw[kmGuide] (-3.14,-1.32) rectangle (-.06,-2.26) (.06,-1.32) rectangle (3.14,-2.26);
 \node at (-1.60,-1.8) {Recurse on zeros};
 \node at (1.60,-1.8) {Recurse on ones};
 \node[gmPanel] at (0,-2.95) {(b) One step of the permutation};
\end{scope}
\end{tikzpicture}
\caption{In (a) the central hub checks equality on opposite arms in separate coordinates. Each arm shows four digits, with one junction per internal tree vertex. In (b) the shaded rectangle exchanges \(L_1\) with \(R_0\). The two resulting intervals are then permuted independently. Block widths are schematic.}
\label{fig:swap}
\end{figure}

For an arm of length \(t\), the total size of all wires and junctions is \(O(t^p)\). At depth \(j\le\lceil\log_2 t\rceil\) there are at most \(2^j\) wires, each of length at most \(\lceil t/2^j\rceil\), and the bounds sum by the geometric series with ratio \(2^{1-p}<1\). A swap of adjacent blocks of lengths \(a,b\) costs \(O((a+b)^p)\) vertices and edges. An empty block can be skipped.

\subsection{A planar permutation network}\label{sec:permutation}

A single swap box exchanges adjacent blocks. We first use such exchanges to sort by a single bit indicating a destination interval, then recursively route the two resulting intervals. Let \(s\le 3q\) labeled positions be given with a prescribed bijection from input positions to output positions. All routing choices are fixed by that bijection before any edge labels are chosen.

\paragraph{Stable partition.} A stable partition by one known bit puts the zero positions first, preserving the relative order within each class. Divide the array into nearly equal halves and stably partition each half. The resulting four blocks are \(L_0,L_1,R_0,R_1\). Apply one swap to the adjacent middle blocks \(L_1,R_0\), leaving \(L_0,R_1\) outside the swap box. This fits in a rectangle. The two recursive networks occupy disjoint rectangles side by side, followed by the swap box below, with the bypassing scalar wires routed to its left and right. Order-preserving connections of scalar contacts can be drawn with no crossings. Adding degree-two scalar vertices where convenient costs at most \(O(s)\) per recursive node of size \(s\). The same geometric-series estimate gives \(O(s^p)\) total size for a stable partition.

\paragraph{Routing to the destinations.} For \(s\le1\) retain the given order. Otherwise divide the destination row into two consecutive intervals of lengths \(\lfloor s/2\rfloor\) and \(\lceil s/2\rceil\). Partition the input positions stably according to the interval containing their destinations. This uses only the prescribed bijection, independently of the chosen labels. The resulting blocks occupy consecutive positions in the same order as the two destination intervals. For each block recursively implement the induced bijection to its interval in a separate rectangle immediately below the first partition. These rectangles have disjoint interiors and their contacts can be joined in order.

At depth \(j\) there are at most \(2^j\) subproblems of size at most \(\lceil s/2^j\rceil\). The total size of the network is therefore
\[
 O\left(\sum_{j=0}^{\lceil\log_2 s\rceil}
       2^j\left\lceil\frac{s}{2^j}\right\rceil^p\right)
   =O(s^p),
\]
since \(p>1\). Every step is deterministic and uses only a stable partition followed by two smaller prescribed permutations.

\subsection{Enforcing the variables and constraints}\label{sec:constraints}

Let the source be a binary CSP as in \cref{lem:routing}. Apply self-constraints as unary restrictions and remove pairs using excluded values. For an empty domain or relation use a single edge of cost one with zero output vectors. Otherwise discard isolated variables. If no constraint remains, use one edge with zero vector contributions and zero cost. In both single-edge cases use hub parameters one.

There are \(s\le3q\) occurrences of variables in binary constraints. Place the occurrence contacts along the top in blocks by variable. For one variable of degree \(h>0\), place a common vertex incident to its \(h\) occurrence edges with scalar outputs \((x_i,0)\) and endpoint coefficients \(h\). Its local total is
\[
               h\sum_i x_i^2-\left(\sum_i x_i\right)^2
                 =\sum_{i<j}(x_i-x_j)^2 .
\]
Restrict each of its edge domains to the variable's allowed values. Put the bottom contacts in consecutive pairs by constraint. Connect the top to the bottom by the fixed permutation of \cref{sec:permutation}, adding degree-two scalar relays at the boundary as needed.

At each constraint, place two distinct degree-two vertices at its bottom contacts and join them by one edge with label domain the allowed ordered pairs \((a,b)\). Its two outputs are \((a,0)\) and \((b,0)\), with unary cost \(2a^2+2b^2\). The two local totals are then \((x-a)^2\) and \((y-b)^2\), using the scalar inputs \(x,y\) of the occurrence wires. These added edges are disjoint because the paired contacts are consecutive. All scalar relays use distinct vertices when needed to avoid loops.

\begin{proof}[Proof of \cref{lem:routing}]
The energy is the sum of the wire penalties and all local totals outside wire interiors. Every unary endpoint charge is counted once, every negative square belongs to a wire interior or to one junction, and each wire penalty is nonnegative. If the CSP is satisfiable, transmit the assignment, encode every ordered digit block canonically, and choose zero-penalty realizations of all equal-endpoint wires. All local totals and penalties are then zero. Conversely, energy below one first forces every wire to carry the same legal word at both endpoints by \eqref{eq:wire1}--\eqref{eq:wire2}. The remaining local totals are then nonnegative integers, so all must vanish. The values at the variable vertices then satisfy every binary constraint. Thus the optimum is zero for yes instances and at least one for no instances.

Since \(s\le3q\), the graph has \(O(q^p)\) vertices and edges. The longest word used has length at most \(3q\).

Outside the wires, every edge domain has size at most \(d^2\). Inside the wires the domain size is at most \(q^{O(1)}d^2\) by \cref{lem:wire}. We have \(\log\bar b=O(q+\log(2d))\). The junction vectors and endpoint charges use powers of \(\bar b\) with exponents at most \(6q\). Thus every coefficient outside the wires has magnitude \(\bar b^{O(q)}\), and every wire has input parameter \(A\le\bar b^{O(q)}\) in \cref{lem:wire}, since its charges are positive integers. The bounds on both magnitudes and bit lengths follow from that lemma. \end{proof}
\section{A row of seven selectors between two continuous centers}\label{sec:selectors}

An edge label in \eqref{eq:energy} contributes a scalar cost and one vector at each endpoint. How can a set of points supply two prescribed vectors independently? Place a center at each vertex, initially at a position \(H\) called its \emph{nominal position}. If \(M\) points assigned to this hub have first moment \(v=\sum_i(p_i-H)\), moving the hub to their mean saves \(\|v\|^2/M\) by \eqref{eq:variance}. Thus we want the rows incident to a hub to vary the first moment while keeping the total number of assigned points fixed.

Each edge gets one row of seven \emph{selectors} (\cref{fig:row}). A selector has two centers whose division of a set of points records a label. The four black selectors exchange points with the hubs. Their signed multiplicities \((-1,3,-3,1)\) cancel a quadratic dependence on position, leaving just the prescribed change of moment. The six links through the intervening white selectors enforce agreement along the row. The use of two nearby centers to represent a choice and of paired perturbations to compare choices draws on Bai, Fomin and Xu~\cite[Lemmas~14--15 and Section~5.2]{BFX}. We give the details needed here, including how to transmit two independent moments in the plane and adjust the scalar cost without changing either moment.

We analyze a single selector and a link between neighbors in \cref{sec:links}, then construct the two sets of points that transmit the moments in \cref{sec:ports}. The remaining steps are to show that every optimum uses the intended assignments, set the costs of these assignments and pass to distinct rational points.

\subsection{Statement and geometric hypotheses}\label{sec:rows}

Let \(G\) be a loopless graph with at least one edge. We place one hub per vertex and a separate row for each edge. The labels of edge \(e\) form the set \(\Xbbb_e=\{-h_e,\ldots,h_e\}\), of size \(m_e=2h_e+1\ge3\). Symmetry lets us reverse the order of the labels by \(x\mapsto -x\). Label \(x\) has prescribed scalar cost \(\ell_e(x)\) and an output vector \(b_{ev}(x)\in\Rbbb^2\) at each endpoint \(v\), expressed in a common coordinate system.

Take an integer \(z\ge 10^6\) bounding the number of edges, the number of vertices, each domain size, and the diameter of the placement of the row midpoints and hubs. Put
\[
 m_0=z^{100},\qquad w=z^{300},\qquad {m_{\mathrm{hub}}}=z^{500},\qquad s=4/m_0.
\]
Here \(m_0\) is the number of core points per selector center before replication in an equal split, \(w\) is the replication factor, and \(m_{\mathrm{hub}}\) is the number assigned to a hub once all rows are synchronized. The large powers separate the excess cost of unequal cutoffs in the unshifted core, at least \(6w/m_0\), from all probe costs combined. Consecutive labels move one coordinate of a selector center by \(s\). We require \(\|b_{ev}(x)\|,|\ell_e(x)|\le s^2\), leaving room to encode the data without disturbing comparisons at scale \(s\).

Each edge has a separate vertical row in its own orthonormal frame, with row midpoint at the local origin and hubs at \(H_\sigma=(\sigma d_{\mathrm{hub},\sigma},0)\) for \(\sigma=\pm1\), where \(10^5\le d_{\mathrm{hub},\sigma}\le z\). Different rows can have different orientations and unequal distances to their two hubs. The seven selector origins in \cref{fig:row} are
\[
 O_j=(0,26(j-3)),\qquad j=0,\ldots,6.
\]
The black selectors at even indices use axes \(e_1=(12,5)/13,\ e_2=(-5,12)/13\), and the white selectors at odd indices use \(e_2,-e_1\). The two \emph{anchors} of a selector are the points one unit from \(O_j\) in either direction along its first axis. The tilt exposes the black selectors to the two hubs and gives their motions a nonzero component toward the hubs. The rational unit vectors and spacing \(26\) give consecutive origins displacement \((24,-10)\) in the white frame, up to sign.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[gm,x=1cm,y=.44cm]
\foreach \k in {-3,-1,1,3}{
\draw[kmGuide] (0,0)--(2.8,\k)--(5.5,\k);
\draw[kmGuide] (11,0)--(8.2,\k)--(5.5,\k);
\node[gmSetV] at (2.8,\k) {};
\node[gmSetV] at (8.2,\k) {};
}
\draw[gmE] (5.5,-3)--(5.5,3);
\foreach \k in {-3,-1,1,3}{\node[kmBlack] at (5.5,\k) {};}
\foreach \k in {-2,0,2}{\node[kmWhite] at (5.5,\k) {};}
\foreach \k/\w in {-3/{-1},-1/{+3},1/{-3},3/{+1}}{\node[kmNumber] at (6.02,\k){$\w$};}
\node[pwpole,label=left:{$H_-$}] at (0,0) {};
\node[pwpole,label=right:{$H_+$}] at (11,0) {};
\end{tikzpicture}
\caption{One edge, shown schematically. Vertical links join the seven selectors. Each orange dot represents a group of points shared between one black selector and a hub (large white disk). The signs beside the black selectors indicate which groups a hub gains or loses when the label increases. The absolute values give the multiplicities.}\label{fig:row}
\end{figure}

The placement must satisfy the following separation conditions.

\begin{enumerate}

\item
  The list of row midpoints and hub positions has pairwise distance at least \(1000\).
\item
  For each of the four black selectors and each of the two sides, take the point \(p_i\) defined in \eqref{eq:selectors3}. It lies on the bisector of the hub and the nearer center of that selector at label zero. At each of these eight points, every hub other than the designated hub \(H_\sigma\) and every anchor in any other row must have squared distance at least \(\|p_i-H_\sigma\|^2+z^{-4}\).
\end{enumerate}

We will place points called \emph{probes} close to these eight positions. The second condition excludes interference from outside the row. We check all comparisons within the row below. We assume that the layout, frame vectors and table entries are available to any specified absolute precision. Translations, rotations and reflections preserve all local comparisons.

\begin{lemma}\label[lemma]{lem:simulation}
Under these hypotheses, for any rational \(0<\varepsilon\le s^2\) we can construct \(n=z^{O(1)}\) distinct rational points in the plane and a rational constant \(c_0\) such that the optimal cost for \(k=|V(G)|+14|E(G)|\) centers differs by at most \(\varepsilon\) from \(c_0\) plus the minimum, over one label \(x_e\) per edge, of
\begin{equation}\label{eq:selectors1}
\sum_e {\ell}_e(x_e)
 -\frac1{m_{\mathrm{hub}}}\sum_v\left\|\sum_{e\ni v} b_{ev}(x_e)\right\|^2.
\end{equation}
The number of points is independent of \(\varepsilon\). For \(Q\) the least power of two at least \(z^{520}/\varepsilon\), the point coordinates are multiples of \(1/(Q(n+1))\) and \(c_0\) is a multiple of \(1/Q\). The construction takes polynomial time in \(z\), the bit length of \(\varepsilon\) and the cost of evaluating the input data to \(O(\log Q)\) bits of absolute precision.
\end{lemma}
The center count allows two centers per selector and one per hub. In \cref{sec:layout} we use the lemma on a subdivision of the graph from \cref{lem:routing}. A denominator \(a_v>0\) in place of \(m_{\mathrm{hub}}\) is handled by multiplying the incident vectors by \(\sqrt{m_{\mathrm{hub}}/a_v}\). To scale the objective by a positive factor, scale the scalar costs by that factor and the vectors by its square root.

\subsection{Selectors and the six synchronization links}\label{sec:links}

\proofref{lem:simulation}
Fix a row and write \(m=2h+1\). In a selector's own coordinates the two anchors are \(\pm(1,0)\). We want a split for each label \(\iota\in\{-h,\ldots,h\}\), all with the same cost. To arrange this, give both clusters equal size and let their vector sums be opposite points on a fixed circle. Set
\[
 \lambda=m_0-2h,\quad h_*^2=\lambda^2+16h^2,\quad r=h_*/m_0,\quad
 r_1(\iota)=\sqrt{h_*^2-16\iota^2},\quad {\mathbf v}(\iota)=(r_1(\iota),4\iota).
\]
The vectors \(\mathbf v(\iota)\) lie on the circle of radius \(h_*\), with endpoints \((\lambda,\pm4h)\). To go from one split to the next we exchange two opposite points whose difference is the desired change in the sum. The \emph{core} of the selector consists of \(w\) copies of the following multiset of \(2m_0\) points. Use \(\lambda\) copies of each anchor and one copy each of \(\pm\mathbf z_a\) for \(-h\le a<h\), where
\[
 \mathbf z_a=(c_a,2)=\tfrac12({\mathbf v}(a+1)-{\mathbf v}(a)).
\]
The \emph{reference centers} of label \(\iota\) are \(\pm\mathbf v(\iota)/m_0\). The radius satisfies \(0.99<r\le1\), and rationalizing the difference of square roots gives \(|r_1(\iota)/m_0-r|\le m^2s^2\). We will later adjust the costs by shifting every copy of \(+\mathbf z_a\) by \((\alpha_a/w,0)\), with \(|\alpha_a|\le z^{15}s\). The reference centers stay fixed throughout this adjustment.

\begin{claim}\label[claim]{cl:selector}
Suppose the two centers are within \(1/10\) of their respective anchors and each core point goes to a nearest center of the pair, with identical copies assigned together. The positive cluster takes \(+\mathbf z_a\) for \(a<\iota\) and \(-\mathbf z_a\) for \(a\ge\zeta\), for two cutoffs \(\iota,\zeta\in\Xbbb_e\), where the notation includes any allowed shifts. Evaluated on the unshifted points, its cost and that of the other cluster sum to at least
\[
   wc_{\mathrm{base}}+6w(\iota-\zeta)^2/m_0
        \qquad (0\le c_{\mathrm{base}}\le12m).
\]
For equal cutoffs the unshifted means are the reference centers, the minimum is \(wc_{\mathrm{base}}\), and moving either center adds \(wm_0\) times its squared displacement. Every label realizes its indicated split strictly at its reference centers, even after the allowed shifts.
\end{claim}
\begin{proof}
First consider the assignments. The numbers \(c_a\) decrease with gaps at least \(8/h_*\), since \(r_1''(t)=-16h_*^2/r_1(t)^3\le-16/h_*\). This order survives the shifts. At either height \(2\) or \(-2\) the squared distance to the positive center minus that to the negative center is strictly decreasing in the first coordinate. This gives the claimed cutoffs.

To compute the cost, put \(\Delta=\iota-\zeta\). Before shifts and replication the cluster sizes are \(m_0\pm\Delta\). Telescoping the successive differences of \(\mathbf v\) gives cluster sums \(\pm(\mathbf v(\iota)+\mathbf v(\zeta))/2\). Each has squared norm
\[
 h_*^2-\tfrac14\|\mathbf v(\iota)-\mathbf v(\zeta)\|^2\le h_*^2-4\Delta^2 .
\]
For equal cutoffs the unreplicated cost at the means is
\[
 c_{\mathrm{base}}=2\lambda+2\sum_a\|\mathbf z_a\|^2-2h_*^2/m_0\le24h<12m,
\]
since \(\|\mathbf z_a\|^2\le5\) and \(h_*^2\ge m_0^2-4hm_0\). By \eqref{eq:variance}, the excess over \(wc_{\mathrm{base}}\) for the unshifted assignment is at least
\[
 w\left(\frac{2h_*^2}{m_0}-\frac{2m_0(h_*^2-4\Delta^2)}{m_0^2-\Delta^2}\right)
 =\frac{2w\Delta^2(4-r^2)}{m_0(1-\Delta^2/m_0^2)}
 \ \ge\ \frac{6w\Delta^2}{m_0}.
\]
For equal cutoffs \eqref{eq:variance} gives the stated displacement cost.

Finally, the two endpoints of each chord have equal squared norm, so
\(\mathbf z_a\cdot\mathbf v(a)=-\|\mathbf z_a\|^2\) and \(\mathbf z_a\cdot\mathbf v(a+1)=\|\mathbf z_a\|^2\). The function \(t\mapsto\mathbf z_a\cdot\mathbf v(t)\) is increasing since \(|r_1'|<1\) and \(|c_a|<1\). Thus at each integer label the sign gives exactly the proposed split and \(|\mathbf z_a\cdot\mathbf v(\iota)/m_0|\ge4/m_0=s\). This margin exceeds the change under every allowed shift.
\end{proof}

\paragraph{Synchronization.}
A \emph{link} joins consecutive selectors. Its purpose is to penalize labels that encode different choices for the edge. For row label \(x\), selector \(j\) should use local label \(\iota_j=\pi_j(x)\). Take \(\pi_j\) to be the identity for white selectors and set \(\pi_{2i}(x)=\mathsf{sgn}(\omega_i)x\) for black ones, with
\[
                 (\omega_0,\omega_1,\omega_2,\omega_3)=(-1,3,-3,1).
\]
The signs determine the direction of point exchanges with the hubs in \cref{sec:ports}. We need the link comparisons to be strict for \emph{all} pairs of local labels, since agreement will follow from a cost comparison.

Orient the link from white to black. In the white frame, reversing both axes if needed, the displacement is \((24,-10)\). Reversing the axes exchanges the reference centers of a selector and preserves its label. For white and black labels \(\iota,\zeta\), respectively, designate the reference centers
\[
 A_\iota=(r_1(\iota)/m_0,s\iota),\qquad D_\zeta=(24-s\zeta,-10+r_1(\zeta)/m_0).
\]
The key points lie along the perpendicular bisector of \(A_0D_0\) (\cref{fig:bisectors}a). Its intersection with the horizontal axis is \((u_*,0)\). At heights \(\nu\delta\) on the bisector take \(p_\nu^*\), where \(\nu=\pm1\) and \(\delta=1/(100m)\). Explicitly,
\[
 u_*=\frac{676-20r}{2(24-r)},\qquad
 p_\nu^*=(u_*+\nu\delta(10-r)/(24-r),\nu\delta),\quad
 a_\nu=-2\nu\delta,\quad d_\nu=2(24-p^*_{\nu,1}).
\]
The coefficients \(a_\nu,d_\nu\) are the first-order rates of change of the squared-distance difference with the two labels, in units of \(s\). Since \(18<d_\nu<21\) and \(|a_\nu|m=1/50\), changing the second label by one dominates any change of the first.

For each target pair \((\ell,t)\in\Xbbb_e^2\), set \(\chi(\ell,t)=1\) if \(\pi_{\mathrm{white}}^{-1}(\ell)=\pi_{\mathrm{black}}^{-1}(t)\) and zero otherwise. For each such pair and each \((\nu,\tau)\in\{-1,1\}^2\) place a \emph{link probe} at
\begin{equation}\label{eq:selectors2}
p=p_\nu^*+
 \frac{s[-a_\nu\ell-d_\nu t+\tau\delta(1+{\chi}(\ell,t))/2]}{2(24-r)}
 (1,0).
\end{equation}
Only the two designated centers can compete for a probe. Indeed, \(p\) lies within \(ms\) of \(p_\nu^*\), with \(14<(p)_1<14.5\) and \(|(p)_2|<0.01\) in the link frame. Both designated centers are less than \(15\) away. Each opposite center has squared distance at least one greater than its designated partner. Projecting onto the row from the white origin gives a displacement between \(12\) and \(14\) toward the black origin and transverse displacement less than \(6\), so every other selector origin in this row is more than \(30\) away. The separation conditions exclude other rows and hubs.

The squared distance to \(A_\iota\) minus that to \(D_\zeta\) is
\[
 s[a_\nu(\iota-\ell)+d_\nu(\zeta-t)+\tau\delta(1+{\chi}(\ell,t))/2]
       +y,\qquad |y|\le100m^2s^2.
\]
This follows by expanding the squares, using the constant reference radii and \(|r_1(\iota)/m_0-r|\le m^2s^2\). The first two terms in brackets sum to zero at the target pair, and otherwise have absolute value at least \(2\delta\). The squared assignment gap is therefore at least \(s\delta/3\).

The link therefore imposes a penalty \(s\delta\) for a mismatch, up to terms depending on just one endpoint and a small error. We cancel the one-endpoint terms in \cref{sec:calibration}. More precisely, the total link cost at the reference centers is
\[
 c_{\mathrm{link}}+sf_1(\iota)+sf_2(\zeta)+s\delta(1-{\chi}(\iota,\zeta))+y_{\mathrm{link}},
 \qquad |y_{\mathrm{link}}|\le1000m^4s^2 ,
\]
where
\[
 f_1(\iota)=-4\delta\sum_\ell|\iota-\ell|,\qquad
 f_2(\zeta)=2m^2(p^*_{+,1}+p^*_{-,1}-48)\zeta
           -m(d_++d_-)\sum_t|\zeta-t|.
\]
For squared distances \(P,Q\), use \(\min(P,Q)=(P+Q)/2-|P-Q|/2\). Summing the half-sums gives a constant and the linear term of \(sf_2\), up to the expansion error. In the absolute differences the two \(\tau\) signs cancel away from the target pair. At the target the amount subtracted, summed over both signs of \(\nu\) and \(\tau\), is \(s\delta(1+\chi)\). This gives the penalty in the display after adjusting the constant. When \(\zeta\ne t\), the two opposite coefficients \(a_\nu\) cancel in the sum of absolute values, leaving \((d_++d_-)|\zeta-t|\) for each \(\ell\) in units of \(s\). When \(\zeta=t\), the sum is \(4\delta|\iota-\ell|\), once per \(\ell\). The errors in the two distance expansions total at most \(1000m^4s^2\) over the \(4m^2\) probes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=1cm,y=1cm]
  \draw[kmGuide,dotted] (.50,2.35)--node[left] {\(-10\)} (.50,.35)
        --node[below] {\(24\)} (5.30,.35);
  \draw[kmGuide] (.50,2.35)--(5.30,2.35);
  \draw[gmE] (.30,2.35)--(.70,2.35) (5.30,.15)--(5.30,.55);
  \node[kmWhite] at (.50,2.35) {};
  \node[kmBlack] at (5.30,.35) {};
  \draw[gmE] (.70,2.35)--(5.30,.55);
  \draw[gmHl,dashed] (2.531,.25)--(3.822,3.55);
  \node[gmV,label=above right:\(A_0\)] at (.70,2.35) {};
  \node[gmV,label=above right:\(D_0\)] at (5.30,.55) {};
  \node[gmSetV,label=right:\(p_+^*\)] at (3.489,2.70) {};
  \node[gmSetV,label=right:\(p_-^*\)] at (3.215,2.00) {};
  \node[gmPanel] at (2.90,-.57) {(a) A link between selectors};
  \begin{scope}[shift={(7.30,0)}]
    \draw[kmGuide,->] (.80,.55)--(2.13,.55) node[below] {\(n_\sigma\)};
    \draw[kmGuide,->] (.80,.55)--(.80,2.30) node[left] {\(t_0\)};
    \draw[gmE] (.80,.55)--(5.60,2.95);
    \draw[gmHl,dashed] (2.30,3.55)--(3.95,.25);
    \draw[kmGuide] (.80,.55)--node[above left,pos=.65] {\(h_i\)} (2.60,2.95)
       --node[above] {\(h_i\)} (5.60,2.95);
    \node[pwpole,label=below:\(H_\sigma\)] at (.80,.55) {};
    \node[gmV,label=right:\(C_i\)] at (5.60,2.95) {};
    \node[gmSetV,label={[xshift=-2pt]above left:\(p_i\)}] at (2.60,2.95) {};
    \node[gmPanel] at (3.05,-.57) {(b) A port at a hub};
  \end{scope}
\end{tikzpicture}
\caption{Probes start near the dashed perpendicular bisectors. (a) The white and black selector origins differ by \((24,-10)\) in the link frame. The two orange points straddle the horizontal axis. (b) The orange point is equidistant from the hub and the exposed black center. For visibility we exaggerate the separation of the orange points in (a) and the tangential displacement in (b).}\label{fig:bisectors}
\end{figure}

\subsection{Sending an arbitrary vector to each of the two hubs}\label{sec:ports}

The \emph{port} on one side of a row consists of probes that switch between its hub and the black selectors as the row label changes. For each label transition we want to exchange four probes for four others, with a prescribed difference between their sums. We first choose positions whose contributions cancel, then adjust them slightly to obtain the desired difference.

Fix a side \(\sigma\) and suppress the edge and hub indices. Use the tangential vector \(t_0=(0,1)\) and the normal \(n_\sigma=(-\sigma,0)\) pointing from \(H_\sigma\) toward the row (\cref{fig:bisectors}b). The \emph{exposed} center of black selector \(2i\) is the one nearer this hub. For \(i=0,1,2,3\) its reference position at label zero is
\[
 C_i=O_{2i}+\sigma r e_1=H_\sigma+x_i t_0+d n_\sigma,\quad
 x_i=26(2i-3)+5\sigma r/13,\quad d=d_{\mathrm{hub},\sigma}-12r/13 .
\]
Place \(p_i\) on the bisector of \(H_\sigma,C_i\), at the same tangential coordinate as \(C_i\). Let \(h_i\) be its distance to either center and \(\kappa_i\) the coefficient of the label change in \eqref{eq:selectors6}, in units of \(s\). Thus
\begin{equation}\label{eq:selectors3}
p_i=H_\sigma+x_i t_0+\frac{d^2-x_i^2}{2d}n_\sigma,\qquad
 h_i=\frac{d^2+x_i^2}{2d},\qquad \kappa_i=10h_i/13 .
\end{equation}
Indeed \(p_i-C_i=-h_i n_\sigma\), and direct substitution gives \(\|p_i-H_\sigma\|^2=h_i^2\). Among row centers only \(C_i\) can compete for this point. The other three exposed black centers are separated from \(C_i\) by at least \(52\) in the tangential direction. Both centers of each white selector are set back by at least \(7r/13\) in the normal direction, and the opposite black centers are farther back still. These margins persist for all reference labels and shifts below. The second separation condition excludes other rows and hubs.

This is where the four black selectors enter. The \(x_i\) form an arithmetic progression, so each coordinate of \(p_i\) is a polynomial in \(i\) of degree at most two. The third finite difference with weights \((-1,3,-3,1)\) vanishes, giving
\begin{equation}\label{eq:selectors4}
\sum_i \omega_i=0,\qquad \sum_i \omega_i p_i=0.
\end{equation}
For each threshold \(a\in\{-h,\ldots,h-1\}\), the first line below puts the first-order switch between labels \(a\) and \(a+1\), while the second prescribes the moment change. Choose four displacements \(q_{i,a}\) satisfying
\begin{equation}\label{eq:selectors5}
\begin{aligned}
 2(C_i-H_\sigma)\cdot q_{i,a}
     &= s\kappa_i\mathsf{sgn}(\omega_i)(a+\tfrac12),\\
 \sum_{i=0}^3 \omega_i q_{i,a} &= b(a+1)-b(a).
 \end{aligned}
\end{equation}
Express the output vectors in this same frame. Pure normal displacements of magnitude at most \(2ms\) solve the four scalar equations in the first line. For \(i=0,3\), add multiples of \(t_0-(x_i/d)n_\sigma\). These directions are orthogonal to \(C_i-H_\sigma\), so the first line still holds. Their determinant has magnitude \(156/d\), and \(|\omega_0|=|\omega_3|=1\). Thus we can solve the second line as well with \(\|q_{i,a}\|\le z^4s\). Place \(|\omega_i|\) copies of \(p_i+q_{i,a}\) as \emph{port probes}.

At black label \(\iota\), the exposed center is
\[
 C_i(\iota)=O_{2i}+\sigma\big((r_1(\iota)/m_0)e_1+s\iota e_2\big).
\]
The squared distance from the shifted point to \(C_i(\iota)\) minus its squared distance to \(H_\sigma\) is
\begin{equation}\label{eq:selectors6}
s\kappa_i[\iota-\mathsf{sgn}(\omega_i)(a+\tfrac12)]+y_{i,a},
                       \qquad |y_{i,a}|\le z^8s^2 .
\end{equation}
Indeed \(-2(p_i-C_i)\cdot\sigma e_2=10h_i/13\), the displacement term is the negative of the first line in \eqref{eq:selectors5}, and the remaining terms are bounded by the reference expansion and the size of the shifts. The difference is nonzero with magnitude at least \(s\kappa_i/3\) on every local label. Thus on synchronized choices \(\iota=\mathsf{sgn}(\omega_i)x\), the hub gains the positive-weight copies and loses the negative-weight copies when \(x\) passes from \(a\) to \(a+1\). All other thresholds stay unchanged.

For each threshold the hub always gets four points at synchronized labels. Their combined first moment about \(H_\sigma\) changes by \(b(a+1)-b(a)\), by \eqref{eq:selectors4} and \eqref{eq:selectors5}. Writing \(M^0_{ev}\) for the total first moment of this port at label \(-h\), the row therefore sends exactly
\[
           4(m-1)\ \text{points},\qquad M^0_{ev}+b_{ev}(x)-b_{ev}(-h)
                 \ \text{as first moment}.
\]
The construction is independent on the two sides. Both use the same four permutations because the derivative in \eqref{eq:selectors6} has the same sign on both sides.

At a hub \(v\) with nominal position \(H_v\) put
\[
 N_v={m_{\mathrm{hub}}}-\sum_{e\ni v}4(m_e-1),\qquad
 o_v=\frac{\sum_{e\ni v}(b_{ev}(-h_e)-M^0_{ev})}{N_v}.
\]
Place \(N_v\) copies of \(H_v+o_v\). Then \(N_v>{m_{\mathrm{hub}}}/2\) and \(\|o_v\|\le z^5/{m_{\mathrm{hub}}}\). When every row is synchronized the hub has exactly \({m_{\mathrm{hub}}}\) assigned points with first moment \(\sum_{e\ni v} b_{ev}(x_e)\) about \(H_v\). Its cost reduction on moving from \(H_v\) to the actual mean is exactly the corresponding squared-norm term in \eqref{eq:selectors1}. The contribution \(N_v\|o_v\|^2\) at the nominal hub is a constant.

\subsection{Unrestricted centers and exact costs of discrete assignments}\label{sec:assignments}

So far we have prescribed center positions. We must show that allowing the centers to move freely still gives one of the assignments just analyzed.

Fix arbitrary local labels. At the reference centers and nominal hubs all link and port comparisons are strict by the estimates following \eqref{eq:selectors2} and \eqref{eq:selectors6}. The foreign-anchor margins \(z^{-4}\) persist because reference centers are within \(z^3s\) of their anchors, probe shifts are at most \(z^4s\), and all distances in the comparisons are at most \(4z\). By \cref{cl:selector} the core assignments are strict as well, and these points cannot be served outside their own selector. The resulting partition, including the hub copies at their hubs, is the \emph{reference partition} of these labels.

\begin{claim}\label[claim]{cl:reference}
For all allowed shifts \(|\alpha_a|\le z^{15}s\), the optimum over unrestricted centers equals the minimum, over reference partitions, of the cost evaluated at their means.
\end{claim}
\begin{proof}
First we use the heavy anchor and hub copies to locate all centers. We then apply the cutoff bound to locate them more precisely, enough to preserve every probe comparison.

There are at most \(24z^3+16z^2<z^4\) probes in total. The reference cost is at most
\[
             S_{\mathrm{core}}+z^{10},\qquad S_{\mathrm{core}}=\sum_{\text{selectors}} wc_{\mathrm{base}} .
\]
Indeed all probe distances are bounded by \(4z\), the hub offsets cost at most \(z^{11}/{m_{\mathrm{hub}}}\), and moving the positive selector points changes the cost at any fixed local assignment by at most \(10\sum|\alpha_a|<1\) when the centers are within \(1/10\) of their anchors. Moreover \(S_{\mathrm{core}}\le84wz^2\).

In a global optimum each selector anchor must have a center within \(z^{-40}\) of it. Otherwise its \(w\lambda\) copies alone cost at least \(w\lambda z^{-80}>S_{\mathrm{core}}+z^{10}\). Likewise the copies at each \(H_v+o_v\) require a center within \(z^{-40}\) of that position. All these neighborhoods are disjoint and exhaust the center budget. Thus selector points are served locally. Use a consistent tie rule for identical copies. By \cref{cl:selector}, evaluating their assignments on the original unshifted selector points gives cost at least \(S_{\mathrm{core}}+6w/m_0\) if any two cutoffs disagree within a selector. Even after subtracting the shift error this exceeds \(S_{\mathrm{core}}+z^{10}\).

Hence all cutoffs agree within each selector and define local labels. The same unshifted comparison yields
\[
 wm_0\sum_{\text{selector centers}}\|c-c_{\mathrm{ref}}\|^2
       +\sum_v N_v\|c_v-(H_v+o_v)\|^2 \le z^{10}+1 .
\]
In particular all centers are within \(z^{-180}\) of the corresponding reference or nominal positions. Such movements change the squared distance comparisons by at most \(20z^{-179}\), smaller than all the margins in \eqref{eq:selectors2} and \eqref{eq:selectors6}. The optimum thus uses precisely a reference partition, even though some local labels could initially be inconsistent with their neighbors.

For every reference partition its mean cost is a feasible partition cost. Conversely an optimum has one of these partitions, by the preceding paragraph. Therefore minimizing the exact mean cost over all local labels is equivalent to continuous \(k\)-means. The argument does not require testing whether a given reference partition remains a Voronoi partition at its own means.
\end{proof}

\paragraph{Cost at the means.}
To adjust the row costs we need the exact effect of the shifts. For label \(\iota\), let \(\eta_a(\iota)\) record which center takes \(+\mathbf z_a\), with value \(1\) for \(a<\iota\) and \(-1\) otherwise. Expanding the squared distances of the shifted points gives the core cost at the reference centers,
\begin{equation}\label{eq:selectors7}
wc_{\mathrm{base}}+\sum_a(2c_a\alpha_a+\alpha_a^2/w)
       -2(r_1(\iota)/m_0)\sum_a\eta_a(\iota)\alpha_a.
\end{equation}
For each sign \(\rho=\pm1\), write \(n_\rho\) for the number of probes assigned to that center in the reference partition and \({\mathbf s}_\rho\) for the sum of their displacement vectors from that center, in local coordinates. Passing from the reference pair to the two actual means, including their probes and shifted core points, subtracts exactly
\begin{equation}\label{eq:selectors8}
\sum_{\rho=\pm1}
 \frac{\|{\mathbf s}_\rho+(1,0)\sum_{\eta_a(\iota)=\rho}\alpha_a\|^2}{wm_0+n_\rho}.
\end{equation}
All assignments in \eqref{eq:selectors7} and \eqref{eq:selectors8} are independent of the shift variables throughout the allowed range. We have \(\|{\mathbf s}_\rho\|\le4z^5\). At a hub, whether or not its incident rows are synchronized, its total moment about the nominal position is bounded by \(6z^5\) and its mass is at least \({m_{\mathrm{hub}}}/2\). Thus the sum of all reductions \eqref{eq:selectors8} and all hub mean reductions is at most \(z^{15}/(wm_0)<s^2\). This coarse bound is used only to force synchronization. The exact terms will be retained when encoding the potentially much smaller signals in \eqref{eq:selectors1}.

\subsection{Forcing synchronization and calibrating the unary costs}\label{sec:calibration}

We use the shifts twice. First we cancel the terms depending on individual labels, leaving the link penalties up to a small error. We show that synchronization persists throughout a box of further shifts. Within that box we then adjust one white selector to realize the exact prescribed cost differences.

\paragraph{Forcing synchronization.}
For each selector \(j\) let \(f_{j,\mathrm{tot}}(\iota)\) be the sum of the \(f_1,f_2\) terms on its incident links. At each black selector \(2i\), for every port probe \(p\) of index \(i\) on either side \(\sigma\), add the term
\[
 s^{-1}\min\{0,\ \|p-C_i(\iota)\|^2-\|p-H_\sigma\|^2\}.
\]
The reference cost of this probe is \(s\) times the displayed term plus its cost at the nominal hub. Including each copy separately therefore captures the entire label dependence of the port probes before taking means. By \eqref{eq:selectors6} and the link bounds, \(|f_{j,\mathrm{tot}}|\le z^{10}\).

First set all selector shifts to
\begin{equation}\label{eq:selectors9}
\alpha^0_{j,a}=\frac{s}{4r}\big(f_{j,\mathrm{tot}}(a+1)-f_{j,\mathrm{tot}}(a)\big).
\end{equation}
These satisfy \(|\alpha^0_{j,a}|\le z^{11}s\). In \eqref{eq:selectors7}, replacing \(r_1(\iota)/m_0\) by \(r\) gives a term with consecutive differences \(-4r\alpha^0_{j,a}\), exactly canceling the differences of \(sf_{j,\mathrm{tot}}\). The replacement error per selector is at most \(2m^3s^2z^{11}s\). Thus at these initial shifts the mean cost of any local labeling is a constant plus
\begin{equation}\label{eq:selectors10}
\sum_e s\delta_e\,(\text{number of failed links in row }e)
                            + y_0,\qquad |y_0|\le z^{24}s^2,
\end{equation}
where a link fails if \(\chi=0\) and \(\delta_e=1/(100m_e)\). The error bound follows by summing the replacement errors, the \(1000m^4s^2\) errors over links, and the mean reductions bounded in \cref{sec:assignments}. It also holds within a single row with the hubs at their nominal positions and their heavy copies omitted.

On one white selector per row allow the shifts to change from \(\alpha^0\) to \(\alpha^0+\beta\), with \(\beta\) in the box \(\mathcal B=\{\beta:\|\beta\|_\infty\le z^{30}s^2\}\). These shifts still satisfy \(|\alpha_a|\le z^{15}s\). For any local labels each derivative of \eqref{eq:selectors7} in a shift variable is bounded in absolute value by \(6\), and \eqref{eq:selectors8} contributes less than one. At most \(z^2\) variables change. The absolute error in \eqref{eq:selectors10} therefore remains below \(z^{35}s^2\). A failed link costs at least \(s/(100z)>2z^{35}s^2\), and any choice of one row label per edge gives a labeling with no failed links. Thus every optimum is synchronized throughout the box.

\paragraph{Exact calibration.}
For each row \(e\), define \(g_e(x,\beta)\) as its cost at synchronized label \(x\), with both hubs at their nominal positions and their heavy copies omitted. Include all core and probe costs at reference positions and subtract all selector mean reductions \eqref{eq:selectors8}. Since the assignments are fixed for each \(x\), this is an explicit quadratic polynomial in \(\beta\) on \(\mathcal B\).

Write \(\Delta_a f=f(a+1)-f(a)\). We want \(\Delta_a g_e=\Delta_a\ell_e\) for every threshold \(a\). The principal term in \(\Delta_a g_e\) has slope \(-4r\) in \(\beta_a\) and is independent of the other coordinates. Correcting the discrepancy using this slope gives the map
\begin{equation}\label{eq:selectors11}
{\psi}_a(\beta)=\beta_a+
       \frac{\Delta_a g_e(\,\cdot\,,\beta)-\Delta_a {\ell}_e}{4r}.
\end{equation}
\begin{claim}\label[claim]{cl:contraction}
The map in \eqref{eq:selectors11} sends \(\mathcal B\) into itself and has Lipschitz constant at most \(1/2\) in the maximum norm.
\end{claim}
\begin{proof}
At zero, \(\|{\psi}(0)\|_\infty\le z^{26}s^2\) by \eqref{eq:selectors10} and \(|{\ell}_e|\le s^2\). To bound the derivative, consider \eqref{eq:selectors7}. The first sum is independent of \(x\) and drops out of each difference. With \(r_1(x)/m_0\) replaced by \(r\), the derivative of the difference with respect to \(\beta_b\) is \(-4r\) if \(a=b\) and zero otherwise, since a white selector uses the identity permutation. These terms cancel the identity in \eqref{eq:selectors11}. Restoring \(r_1(x)/m_0\) contributes at most \(4m^2s^2\) per derivative entry before division by \(4r\). The derivative of \eqref{eq:selectors8} contributes at most \(20z^5/(wm_0)\) per entry of a consecutive difference by the moment bounds. The resulting absolute row sums are at most
\[
          \frac{m}{4r}\left(4m^2s^2+\frac{20z^5}{wm_0}\right)<1/2.
\]
The derivative bound and the estimate at zero imply that \({\psi}\) maps the box into itself.
\end{proof}
By \cref{cl:contraction} and the contraction mapping theorem, iteration from zero converges to a fixed point \(\beta^*\) there. At the fixed point every difference of \(g_e-{\ell}_e\) vanishes. Thus for a computable constant \(c_{e,\mathrm{row}}\) the row contributes exactly
\begin{equation}\label{eq:selectors12}
g_e(x,\beta^*)=c_{e,\mathrm{row}}+{\ell}_e(x).
\end{equation}
Here a computable real constant may be approximated to any specified precision. One may evaluate \(c_{e,\mathrm{row}}\) at the first label using \eqref{eq:selectors12}.

Summing \eqref{eq:selectors12} over rows, adding the costs of the hub copies and subtracting the hub mean reductions of \cref{sec:ports} gives exactly \eqref{eq:selectors1} plus
\[
                 C_*=\sum_e c_{e,\mathrm{row}}+\sum_v N_v\|o_v\|^2 .
\]
This proves the simulation for real points with repetitions.

\subsection{Precision and implementation}\label{sec:precision}

We now approximate the real instance and \(C_*\) simultaneously, using one rounding step for all point occurrences. Translate one hub to the origin before computing the coordinates. All point norms are then at most \(4z\). The number \(n\) of occurrences is at most \(z^{503}\), since each selector has \(2wm_0\) core points, each hub at most \(m_{\mathrm{hub}}\) copies, and there are fewer than \(z^4\) probes.

\paragraph{Computing the shifts.}
With \(Q\) as in the lemma, take \(\theta=1/(100Qz^{12})\). Iterate \eqref{eq:selectors11} from zero, evaluating each update to maximum-norm error at most \(\theta/8\) and clipping it to \(\mathcal B\). Clipping cannot increase the distance to the fixed point. After \(j\) iterations the error is at most \(2^{-j}\|\beta^*\|_\infty+\theta/4\), so \(O(\log Q)\) iterations give error at most \(\theta\). This changes any coordinate by at most \(\theta/w\) and the constant evaluated at the first labels by at most \(7z^2\theta\), by the derivative bounds above.

Within one update, the formulas use a bounded number of successive layers of products and divisions, with sums of \(z^{O(1)}\) terms. All intermediate magnitudes and reciprocal denominators in the row formulas are \(z^{O(1)}\). The square roots defining \(h_*\) and \(r_1\) have arguments bounded away from zero. The signs of the probe comparisons are determined by the indices and the displayed margins. Thus absolute errors grow by at most a polynomial factor in \(z\) within one update, even when subtracting large costs. The same estimates apply to evaluating the coordinates and \(C_*\). Using \(O(\log Q)\) working bits with a sufficiently large constant therefore suffices for the update accuracy and for final errors below \(1/(4Q)\) in each coordinate and \(C_*\), including the iteration errors.

\paragraph{Separating coincident points.}
Round these approximations to multiples of \(1/Q\), within \(1/Q\) of the exact values. Call the rounded constant \(c_0\). Add \(j/(Q(n+1))\) to the first coordinate of occurrence \(j\), for \(1\le j\le n\). The first coordinates now have distinct residues modulo \(1/Q\). Each point moves by at most \(3/Q\) from its exact position, so a squared pair distance changes by at most \(200z/Q\). For any nonempty cluster \(A\),
\[
   \min_y\sum_{i\in A}\|p_i-y\|^2
       =\frac{1}{|A|}\sum_{\{i,j\}\subseteq A}\|p_i-p_j\|^2 .
\]
Hence \emph{every} partition cost changes by at most \(200nz/Q\), and so does the optimum. Including the error of the constant gives \((200nz+1)/Q<\varepsilon\), as required. The rounding argument applies even if a different partition becomes optimal.
This proves \cref{lem:simulation}.\hfill\(\square\)
\section{Placing the rows and preserving the gap}\label{sec:layout}

To use \cref{lem:simulation} on the graph of \cref{lem:routing}, we must place all rows at once. A probe that compares a selector with its designated hub must be farther from every other hub and from every anchor in a different row. A circle packing gives these inequalities simultaneously, even at a hub of high degree. We use the packing to prove that a finite search for rational positions succeeds.

\begin{lemma}\label[lemma]{lem:realization}
Let a planar loopless multigraph with \(m_{\mathrm{in}}\) vertices and edges in total have energy \eqref{eq:energy}. Suppose its edge domains have size at most \(d_0\ge1\) and its rational coefficients have at most \(b_0\) bits each. Under the promise that the minimum energy is zero or at least one, we can distinguish these two cases by one instance of continuous planar \(k\)-means on distinct integer points with an integer threshold. The zero case gives a yes instance. The number of centers is \(O(1+m_{\mathrm{in}})\), and the construction time and output length are at most
\[
            2^{(1+m_{\mathrm{in}})^{O(1)}}(d_0+b_0+1)^{O(1)}.
\]
\end{lemma}

\proofref{lem:realization}
If the graph has no edges, including when it has no vertices, the energy is zero. We return the origin with one center and threshold zero. Otherwise we first remove parallel edges by subdivision, then use disk tangencies to locate the rows. Once we have a rational layout, we scale the costs to fit \cref{lem:simulation} and place the decision threshold halfway across the scaled gap. We give these steps in the rest of the section.

\subsection{A separate contact for each edge}\label{sec:layout-simple}

Two disks have at most one point of external tangency, so parallel edges would have to share a row. We subdivide each edge with its own new hub. The two halves choose labels independently from copies of the old domain. Each retains the old vector at its original endpoint, and the first half carries the old scalar cost.

To force agreement we bound the sum of the absolute values of the old terms even when the halves disagree. Such a bound is
\[
 B=\sum_e\max_x |c_e(x)|+
 \sum_v\frac{\max(1,\tau_v)}{a_v}
           \left(\sum_{e\ni v}\max_x\|u_{ev}(x)\|_1\right)^2 ,
\]
since \(\|y\|_{\tau_v}^2\le\max(1,\tau_v)\|y\|_1^2\). Put \(\kappa=\lceil B\rceil+2\) and index the old labels by consecutive integers starting at zero. The new hub has parameters \(a=\tau=1\). When the two halves choose indices \(i,j\), they send \((\kappa i,0),(\kappa j,0)\) to this hub and add \(2\kappa^2 i^2,2\kappa^2 j^2\) to their costs. The net addition is
\[
     2\kappa^2(i^2+j^2)-\kappa^2(i+j)^2=\kappa^2(i-j)^2 .
\]
Agreement therefore preserves every old energy, and a single disagreement raises the total to at least \(\kappa^2-B>1\).

We discard isolated hubs. For each domain of even size or size one, we add copies of a label until the domain has odd size at least three, as required by \cref{lem:simulation}. Duplicates retain the same index in the penalty calculation. The resulting simple planar graph has size \(m=O(m_{\mathrm{in}})\), counting vertices and edges, and largest domain size \(\bar d\le d_0+2\).

\subsection{Hubs and rows from a circle packing}\label{sec:layout-packing}

We place each hub at a disk center and each row midpoint at the tangency of the two corresponding disks. The row is perpendicular to the line joining the two hubs (\cref{fig:packing}). We need a quantitative lower bound on the smallest disk radius. It controls how far we must enlarge the drawing to accommodate the rows, and hence the parameter \(z\) that controls the number of points.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[gm,x=1.65cm,y=1.65cm]
 \draw[gmE] (0,0) circle[radius=1.2] (2,0) circle[radius=.8]
            (1.32,1.223765) circle[radius=.6];
 \fill[gmSetColor,fill opacity=.13] (.6,0) circle[radius=.6];
 \draw[kmGuide,dashed] (.6,0) circle[radius=.6];
 \draw[kmGuide] (0,0)--(2,0);
 \draw[gmHl] (1.2,-.42)--(1.2,.42);
 \node[pwpole,label=left:{\(H\)}] at (0,0) {};
 \node[pwpole,label=right:{\(H'\)}] at (2,0) {};
 \node[pwpole,label=above:{\(U\)}] at (1.32,1.223765) {};
 \node[kmBlack,label=below right:{\(P_e\)}] at (1.2,0) {};
 \node[gmSetV,label=below:{\(M\)}] at (.6,0) {};
\end{tikzpicture}
\caption{The red row passes through the contact \(P_e\) of the disks at \(H,H'\). The shaded disk with diameter \(HP_e\) lies inside the disk at \(H\). Its center \(M\) is closer to \(H\) and \(P_e\) than to any other hub or contact. The probes on this side of the row will lie near \(M\).}
\label{fig:packing}
\end{figure}

The subdivided graph has at least three vertices. We can connect its components and extend it to a plane triangulation on the same vertices by adding edges. To obtain an interior disk of known radius, insert a new vertex \(D\) in a face \(ABC\), join it to the three corners and choose \(ABD\) as the outer face. Then \(C\) is interior and adjacent to all three outer vertices. The number \(N\) of vertices is one more than the number of hubs, so \(N\le m+1\). The added edges and vertex serve only to obtain a packing.

By the circle packing theorem for plane triangulations~\cite{Stephenson}, there are disks with disjoint interiors whose tangencies realize this embedding. By a M\"obius transformation we may take the three outer disks to be mutually tangent unit disks and the others to lie in the bounded gap between them. Thus the radius at \(C\) is \(2/\sqrt3-1>1/10\). All radii are at most one, and we may translate the centers into \([-3,3]^2\).

We use the following elementary form of the ring lemma of Rodin and Sullivan~\cite{RS}. What matters for the construction is that \(\log(1/\eta_0)\) is polynomial in \(N\).

\begin{claim}\label[claim]{cl:radius}
Every disk has radius at least \(\eta_0=\tfrac1{10}(100N^2)^{-N^2}\).
\end{claim}
\begin{proof}
If one neighbor of an interior disk is very small, disjointness forces a whole run of small neighbors. The angles around the disk then cannot add up to \(2\pi\). We turn this observation into a bound for one step between neighbors and apply it along paths from \(C\).

For an interior disk of radius \(R\) and degree \(D_v\), let \(R_i\) be the cyclic list of neighboring radii and put \(w_i=R_i/(R+R_i)\). The angle between consecutive neighbors, measured at the central disk's center, is \(2\arcsin\sqrt{w_iw_{i+1}}\) by the cosine law, hence at most \(\pi\sqrt{w_iw_{i+1}}\). These angles sum to \(2\pi\), since the incident faces are triangles. For any two neighbors \(i,j\), disjointness and the same cosine law give a lower bound of \(2\sqrt{w_i w_j}\) on the smaller angle.

Suppose a run of \(b\le D_v-2\) consecutive values is at most \(\eta\), and let \(u,v\) be the two flanking values. Bounding the angle through the run from both sides gives
\[
 2\sqrt{uv}\le\pi\big(\sqrt{u\eta}+\sqrt{v\eta}+b\eta\big).
\]
If both \(u,v\) exceeded \(100D_v^2\eta\), division by \(\sqrt{uv}\) would bound the right side by \(\pi(2/(10D_v)+b/(100D_v^2))<2\), a contradiction. Thus the run grows by at least one when we multiply its bound by \(100D_v^2\). Starting at a minimum we obtain \(D_v-1\) values at most \(\rho=(100D_v^2)^{D_v-2}\min_i w_i\). If \(\rho<1/(100D_v^2)\), the angle sum is at most \(\pi((D_v-2)\rho+2\sqrt\rho)<2\pi\), a contradiction. Hence every neighbor has radius at least \(R(100D_v^2)^{-D_v}\).

The interior vertices induce a connected graph. A curve between two of them that stays inside the outer triangle and crosses edges transversely gives a walk by choosing an interior endpoint of each crossed edge. Consecutive choices lie on a common triangular face. Starting from \(C\), at most \(N\) steps of degree at most \(N\) now give the claimed bound.
\end{proof}

\paragraph{Separation of locations.}
Write \(P_e\) for the contact of disks of radii \(R_1,R_2\) at \(H,H'\). A third disk of radius \(R_3\) with center \(U\) satisfies
\[
 \|U-P_e\|^2
 \ge R_3^2+\frac{4R_1R_2}{R_1+R_2}R_3
 \ge R_3^2+2\eta_0 R_3
 > (R_3+\eta_0/2)^2 .
\]
The first inequality follows by expanding the squared distance to \(P_e=(R_2H+R_1H')/(R_1+R_2)\) and using the lower bounds \(R_i+R_3\) on the distances to \(U\). Every other contact lies on a third disk because the graph is simple. Thus all hub and row locations are pairwise at least \(\eta_0/2\) apart.

\paragraph{Clearance at the probes.}
For each incidence \(H,P_e\), the probes of \eqref{eq:selectors3} will be near the midpoint \(M=(H+P_e)/2\) after enlargement. Every other hub or contact \(U\) lies outside the open disk at \(H\). Hence
\begin{equation}\label{eq:layout-margin}
 \|U-M\|^2-\|H-M\|^2
 =\tfrac12\big(\|U-H\|^2-\|P_e-H\|^2+\|U-P_e\|^2\big)
 \ge \eta_0^2/8 .
\end{equation}

\subsection{Finding a rational layout}\label{sec:layout-search}

The inequalities have slack, so the algorithm can find a layout without computing the packing. Set
\[
        \Lambda=\lceil 10^{12}\eta_0^{-4}\rceil .
\]
We search a grid of mesh \(1/\Lambda\) in \([-10,10]^2\) for hub positions. For each row we also search the same mesh in \((0,1)\) for an interpolation coefficient between its two hubs. We require pairwise distances of at least \(\eta_0/4\) and the left side of \eqref{eq:layout-margin} to be at least \(\eta_0^2/16\) for all the indicated triples. Squaring distances makes all tests rational.

Rounding the packing to this mesh gives a feasible choice. Each interpolation coefficient and its complement are at least \(\eta_0/2\) before rounding, since they are ratios of one radius to the sum of two. A rounded hub or interpolated location moves by at most \(100/\Lambda\), using the box diameter of less than \(30\). The resulting error in the squared-distance difference is at most \(10^5/\Lambda<\eta_0^2/16\). The search has \(O(m)\) grid variables with \(O(N^2\log N)\) bits each, so it takes \(2^{m^{O(1)}}\) time.

We now multiply the layout by \(\Lambda\). The minimum separation \(\Lambda\eta_0/4\) exceeds both \(1000\) and the required hub-to-row distance \(10^5\). The margin in \eqref{eq:layout-margin} is now at least \(\Lambda^2\eta_0^2/16\). To transfer this bound to the probes, recall that \(|x_i|\le79\) in \eqref{eq:selectors3} and \(d\) differs from the hub-to-row distance by less than one. The tangential distance of \(p_i\) from the scaled midpoint is at most \(79\), and its normal distance is at most \(1/2+79^2/(2d)<1\). An anchor of a different row is within \(80\) of its row midpoint. In a box of diameter \(30\Lambda\), moving the test point and the competing location by at most \(100\) each changes the squared-distance difference by less than \(10^6\Lambda\). The remaining margin exceeds one, which suffices for \cref{lem:simulation}.

We may therefore use
\[
 z=10^6+100\Lambda+m+\bar d,\qquad
 \log z\le m^{O(1)}+O(\log(2d_0)).
\]
This bounds the diameter, the vertex and edge counts and all domain sizes. Any larger integer also works. Normalizing each segment between hubs and taking a perpendicular gives the row frames by rational arithmetic and square roots.

\subsection{Matching the energy and setting the threshold}\label{sec:layout-scaling}

We must express \eqref{eq:energy} using ordinary Euclidean norms, the common denominator \(m_{\mathrm{hub}}=z^{500}\) and entries bounded by \(s^2\), where \(s=4/z^{100}\) as in \cref{sec:selectors}. We use the data of the simple graph. For each hub let \(T_v(y_1,y_2)=(y_1,\sqrt{\tau_v}\,y_2)\). Set
\[
 b_{ev}(x)=\frac{\sqrt{m_{\mathrm{hub}}/a_v}}{Z} T_v u_{ev}(x),
 \qquad \ell_e(x)=c_e(x)/Z^2 ,
\]
where \(Z\ge1\) is the least power of two making \(\|b_{ev}(x)\|,|\ell_e(x)|\le s^2\) for every entry. These tests use squared rational comparisons. Each coordinate of \(b_{ev}(x)\) is a signed square root of a nonnegative rational, so we can evaluate it to any requested absolute precision in polynomial time in the input and precision lengths. The two vectors of each row can be chosen independently. At a fixed hub all incident vectors undergo the same linear map, so \eqref{eq:selectors1} equals \(\energy(x)/Z^2\) for every labeling.

The unit gap has become \(g=Z^{-2}\). We apply \cref{lem:simulation} with \(\varepsilon=\min(s^2,g/100)\). For its rational constant \(c_0\), the resulting optimum is at most \(c_0+g/100\) in the zero case and at least \(c_0+99g/100\) otherwise. The threshold \(c_0+g/2\) separates them.

The lemma already gives \(n\) distinct points with common denominator \(Q(n+1)\), where \(Q\) is the least power of two at least \(z^{520}/\varepsilon\), and \(Qc_0\) is integral. Since \(Q\ge 2Z^2\) and both are powers of two, \(Q\) also clears the denominator of \(g/2\). Multiplying coordinates by \(Q(n+1)\) and the threshold by its square gives the desired integer instance. This last operation is exact.

\paragraph{Size and precision.}
The center count is linear in \(m\) by \cref{lem:simulation}. The construction uses \(z\le n\le z^{O(1)}\) points since there is at least one row. To bound individual integers, note that every original coefficient has magnitude at most \(2^{b_0}\), as do the reciprocals of the positive hub parameters. In \(B\), the number of nonzero summands and each degree are at most \(m\). Also every label index is less than \(\bar d\). Since \(m,\bar d\le z\), all revised coefficients and reciprocal hub parameters have magnitude at most \((z\,2^{b_0})^{O(1)}\). It follows from the entry bounds defining \(Z\) and the choice of \(Q\) that
\[
                  \log Z+\log Q=O(b_0+\log z).
\]
Before integer scaling the points have norm \(O(z)\) and \(|c_0|\le z^{O(1)}\), since both the clustering cost and the objective \eqref{eq:selectors1} are polynomially bounded in \(z\). Thus each integer coordinate and the threshold need only \(O(b_0+\log z)\) bits.

Computing \(B\) exactly takes polynomial time in the input length. The layout search takes \(2^{m^{O(1)}}\) time, and all remaining arithmetic and the simulation take polynomial time in \(z\) and the input length. Substituting the bounds on \(z\) and \(m\) gives the promised construction time and output length. This proves \cref{lem:realization}.\qed
\section{From sparse satisfiability to planar clustering}\label{sec:consequence}

The reduction separates the roles of the number of variables and the size of their domains. Only the former determines the bound on the number of centers. We exploit this by grouping a sparse formula on \(s\) variables into \(r\) bundles. This gives \(k=O((r\log(2r))^{p_*})\) and \(\log n=O(s/r)\) when \(r\) is a sufficiently small power of \(s\). In the logarithm of the running time \(n^{O(k^\alpha)}\), the factor \(1/r\) then outweighs \(r^{p_*\alpha}\) precisely when \(p_*\alpha<1\).

\begin{theorem}\label{thm:reduction}
A binary constraint satisfaction instance with indexed domains, explicit pair tables, maximum degree three and \(q\ge1\) variables of domain size at most \(d\ge2\) can be reduced deterministically to continuous planar \(k\)-means on \(n\ge d\) distinct integer points with an integer threshold. The number of centers is \(k=O(q^{p_*})\). The time and the total bit length of the output are at most \(2^{q^{O(1)}}(2d)^{O(1)}\). Each coordinate and the threshold use \(q^{O(1)}\log n\) bits.
\end{theorem}
\begin{proof}
We index each domain starting at zero to put it inside \(\{0,\ldots,d-1\}\). By \cref{lem:routing} we obtain a planar graph of size \(O(q^{p_*})\) with minimum energy zero for satisfiable instances and at least one otherwise. Its edge domains have size at most \(q^{O(1)}d^2\) and the entries use \(b_0=q^{O(1)}\log(2d)\) bits. In \cref{lem:realization} the exponential factor is therefore \(2^{q^{O(1)}}\), the other factor is polynomial in \(q,d\), and the center count is \(O(q^{p_*})\).

For the precision bound, we increase \(z\) in \cref{sec:layout-search} to the maximum of its stated value and the supplied bound \(d\). This preserves the running time and center bounds. Even in its trivial cases, \cref{lem:routing} produces at least one edge. Thus \(n\ge z\ge d\) and \cref{sec:layout-scaling} bounds the bits per integer by \(O(b_0+\log z)=q^{O(1)}\log n\).
\end{proof}

\begin{corollary}\label[corollary]{cor:parameter}
The decision version of continuous planar \(k\)-means is \(\mathsf W[1]\)-hard parameterized by \(k\), even for distinct integer points and an integer threshold.
\end{corollary}
\begin{proof}
Reduce from \textsc{Clique} parameterized by the requested clique size \(h\), a \(\mathsf W[1]\)-complete problem~\cite{Cygan}. We can assume \(h\ge2\) and a simple graph with \(N\ge2\) vertices. Make one variable for each of the \(h\) positions of a clique, with domain the vertices. Require adjacency between each pair of positions. Since the graph has no loops, all chosen vertices must be distinct.

For each position make \(h-1\) copies, one per adjacency constraint, and link consecutive copies in a path by equality constraints. Each copy participates in at most three constraints. Apply \cref{thm:reduction} with \(q=h(h-1)\) and \(d=N\). The time is \(2^{h^{O(1)}}N^{O(1)}\) and \(k=O(h^{2p_*})\), as required for a parameterized reduction.
\end{proof}

\subsection{Grouping sparse 3-SAT}\label{sec:grouping}

Each literal occurrence has two roles. It must agree with all occurrences of the same variable and contribute to satisfying its own clause. These tests are local in two different orders of the occurrences. We connect the orders by permuting bits in bundles. Here the intermediate graph may be arbitrary, since \cref{thm:reduction} takes care of planarity. The goal is to limit both the number of variables and their degrees.

\begin{lemma}\label[lemma]{lem:grouping}
Let \(r\) be a power of two with \(2\le r\le s\). Given a 3-CNF formula on \(s\) variables with \(O(s)\) clauses, one can construct an equivalent binary constraint satisfaction instance of maximum degree three on \(O(r\log(2r))\) variables with domain size \(2^{O(s/r)}\). The construction takes \(2^{O(s/r)}s^{O(1)}\) time.
\end{lemma}
\begin{proof}
We first prepare the bundles and then realize the permutation using a graph of switches. Each switch handles many bits at once, which keeps the number of variables small.

If a clause is empty, we return a fixed unsatisfiable instance. Otherwise we repeat literals in short clauses to obtain three positions per clause, and add tautologies until there are at least \(s\) clauses. Write \(a=\Theta(s)\) for the resulting number of literal occurrences. Each occurrence carries one bit, the truth value of the underlying variable before applying the sign. At the input, we order the occurrences by variable so that we can check agreement. At the output, we order them by clause so that we can check satisfaction.

We divide each ordered list into \(r\) bundles of \(b=3\lceil a/(3r)\rceil\) bits, padding the end with dummy positions and extending the permutation arbitrarily on these. Clauses therefore never straddle bundles. Each input and output bundle becomes a variable whose value is its bit vector. We restrict each input domain to vectors that agree on occurrences of the same variable, and check agreement across consecutive bundle boundaries with binary constraints. Each output domain allows exactly the vectors satisfying its clauses with the prescribed literal signs.

\paragraph{Decomposing the permutation.}
We can replace one permutation of \(rb\) positions by \(b\) permutations of \(r\) positions. Form a bipartite multigraph on the input and output bundles, with an edge for each position joining its source bundle to its destination. The graph is \(b\)-regular, so its edges split into \(b\) perfect matchings. Indeed, a set of \(j\) input bundles has \(bj\) edges and hence at least \(j\) neighbors. Hall's theorem gives a perfect matching, after whose removal the remaining graph is regular again. Augmenting paths find the matchings in polynomial time. We reorder the bits locally at each end so that position \(i\) in each bundle is reserved for matching \(i\). Each matching now specifies one permutation of the bundles.

\paragraph{Routing the bits in parallel.}
We use the recursive permutation network of Bene\v{s}~\cite{Benes}, with \(O(r\log r)\) two-input two-output switches. See also Waksman~\cite{Waksman}. We recall why the same network can implement all \(b\) permutations in parallel. For \(r=2\) use a single switch. Otherwise pair the inputs at a first layer of switches and pair the outputs at a last layer. Between the layers place two copies of the network of size \(r/2\). For a desired permutation, the corresponding edges from input pairs to output pairs form a 2-regular bipartite multigraph. Color the edges of each even cycle alternately, sending one color through each copy. Every pair now uses each copy just once. Each copy needs only a permutation, so induction determines all switches. For powers of two \(r\ge2\), the number \(u(r)\) of switches satisfies \(u(2)=1\) and, for \(r>2\), the recurrence \(u(r)=2u(r/2)+r\).

All \(b\) permutations use the same network, with the setting of each switch fixed separately for each bit position. One variable per switch stores two input vectors of \(b\) bits each. The settings determine the two output vectors. Each connection gives a binary constraint equating the prescribed output vector with its destination input vector, accounting for the local reorderings at the two ends of the network. Every satisfying assignment of the formula extends to a consistent choice of all switch values. Conversely, the switch constraints force the prescribed permutation, so the output tests verify every clause under the assignment given by the input bundles.

An input bundle has at most two agreement constraints and one connection to the network. An output bundle has just one connection. We split each degree-four switch into two variables joined by an equality constraint, assigning two connections to each. Intersecting any parallel constraints gives a binary instance of maximum degree three with \(q=O(r\log(2r))\) variables. The domain bound \(d=2^{2b}\) suffices even for the switch variables. Each table has at most \(d^2\) entries, so all tables can be constructed in \(2^{O(s/r)}s^{O(1)}\) time.
\end{proof}

\Needspace{10\baselineskip}
\subsection{Proof of the lower bound}\label{sec:lower-proof}

\restatetheorem{thm:lower}{\lowerstatement}
\begin{proof}
Suppose that for some \(0\le\alpha<\alpha_*\) and \(\rho>0\) there is such an algorithm on inputs with the stated bit bound. We choose \(r\) small enough both to control the construction time and to meet this bound on individual integers.

Let \(p=p_*\). We decide formulas with an empty clause immediately. For every other sparse 3-CNF formula on \(s\) variables, we apply \cref{lem:grouping} and then \cref{thm:reduction} with the domain bound \(d=2^{2b}\) from the grouping proof. Thus \(\log d=\Theta(s/r)\), even if some domains use fewer labels. Write \(n\) for the number of output points, \(\ell\) for the total output length, \(L\) for the maximum bit length of any coordinate or the threshold, and \(T\) for the combined construction time. Since \(q=O(r\log(2r))\), some fixed constant \(c\ge1\) gives
\begin{equation}\label{eq:consequence2}
\begin{aligned}
 k&=O\big(r^p\log^p(2r)\big),\\
 \log(T+n+\ell)&=O\big(r^c+s/r+\log s\big),\\
 L&=O(r^c\log n),\qquad \log n\ge\log d .
\end{aligned}
\end{equation}

Choose a fixed rational \(\delta>0\) with \(c\delta<\min\{1,\rho\}(1-\delta)\). For sufficiently large \(s\), take \(r\) to be the largest power of two at most \(s^\delta\), so \(s^\delta/2<r\le s^\delta\). We have \(r^c\le s/r\), which gives \(\log(T+n+\ell)=O(s/r)\). At the same time,
\[
 r^c\le s^{c\delta}=o\big((s/r)^\rho\big)=o\big((\log n)^\rho\big)
\]
by the lower bound on \(n\). Thus each coordinate and the threshold use \(O((\log n)^{1+\rho})\) bits.

The assumed algorithm takes \(n^{O(k^\alpha)}\ell^{O(1)}\) bit operations. Including the reduction, the logarithm of the running time for sparse 3-SAT is
\[
 O\left(\frac sr\left(1+r^{p\alpha}\log^{p\alpha}(2r)\right)\right)
   = O\big(s^{1-\delta(1-p\alpha)/2}\big).
\]
The last estimate absorbs the polylogarithm in half the positive saving given by \(1-p\alpha>0\). Taking \(\gamma=\delta(1-p\alpha)/2>0\) contradicts Almost ETH.
\end{proof}
\Needspace{13\baselineskip}
\section{The remaining gap}\label{sec:conclusion}

Under Almost ETH the infimum is \(1/2\) for integer points with coordinates of polynomial magnitude (\cref{sec:results}). For unrestricted rational inputs the same hypothesis gives
\[
    0.6949995837\ldots=1/p_*\ \le\ \xi\ \le\ 28/29=0.96551724\ldots\,.
\]
Is the lower bound tight? A connection satisfying \cref{lem:wire} with size \(O(t^p)\) for \(1<p<p_*\) would raise the lower bound to \(1/p\).

For a matching upper bound it would suffice to strengthen the invariant \(M_0D^{1/28}=O(k)\) of \cref{sec:finaldiagram} to \(M_0D^{p_*-1}=O(k)\), with the same costs, stopping rule and preservation of an optimum. Indeed \(\min\{M_0,D\}^{p_*}\le M_0D^{p_*-1}\).

\par\bigskip\noindent{\small\textbf{AI use.} OpenAI’s ChatGPT and Codex were used to develop the proofs and prepare the manuscript.\par}
\clearpage
\pdfbookmark[1]{References}{references}

\end{document}